\documentclass[11pt]{article}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdfauthor={Tom Light},pdftitle={Regularity of H-solutions of the homogeneous Landau equation with very soft potentials}}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\one}{\mathbf 1}
\newcommand{\HH}{\mathcal H}
\newcommand{\GG}{\mathcal G}
\newcommand{\D}{\mathcal D}
\newcommand{\PP}{\mathcal P}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{\vspace{-2em}Regularity of \(H\)-solutions of the homogeneous\\ Landau equation with very soft potentials}
\author{Tom Light}
\date{\small January 1, 2027 \quad$\cdot$\quad Version 3}
\begin{document}
\maketitle
\begin{abstract}
We prove that every \(H\)-solution of the three-dimensional spatially
homogeneous Landau equation with \(-3\le\gamma<-2\) and finite initial
mass, energy and entropy is smooth at positive times and uniformly
bounded in velocity on compact positive-time intervals. We bound
each time derivative by a constant times the density at the same
velocity at a later time. For \(0<\tau<T<t_+\) in the interval of
existence and each integer \(j\ge0\), we prove
\(\sup_{\tau\le t\le T}|\partial_t^j f(t,v)|\le C_j f(t_+,v)\)
with \(C_j\) independent of \(v\). This bound justifies repeated
time differentiation of the collision coefficients without assuming
any moment above order two.
The proof starts from monotonicity of the entropy lost under Gaussian
convolution at each fixed scale. It gives monotonicity of Fisher
information in \([0,\infty]\) and uniform \(H^\beta\) bounds for
\(\sqrt f\) after any positive waiting time, for every \(0\le\beta<2/|\gamma|\).
In the Coulomb case the supremum bound for \(f\) depends only on the
macroscopic data and the waiting time. Uniqueness from the initial
trace remains open.
\end{abstract}

\section{Entropy loss and regularity}
Does the homogeneous Landau equation regularize every \(H\)-solution
with finite mass, energy and entropy? Golse, Imbert, Ji and Vasseur
\cite[Introduction]{GIJV} ask this question for very soft potentials.
Since uniqueness in this class is unsettled, constructing a smooth
solution for each initial datum would leave open the behavior of other
solutions with the same trace. We work throughout with the given solution.

Write \(m(v)=(1+|v|^2)^{1/2}\), \(v\in\R^3\), and let
\(\nu=-\gamma\in(2,3]\), \(\lambda=3-\nu\in[0,1)\).
For \(z\ne0\), put \(\widehat z=z/|z|\) and
\[
 K(z)=\frac{|z|^{2-\nu}}{8\pi}(I-\widehat z\otimes\widehat z),
 \qquad b_0(z)=\Div K(z)=-\frac{z}{4\pi |z|^\nu}.
\]
In distributions, \(c_\lambda=-\Div b_0\) is the unit point mass
\(\delta_0\) for \(\lambda=0\) and
\(\lambda |z|^{-\nu}/(4\pi)\) otherwise. Indeed the inward flux at
radius \(r\) is \(r^\lambda\). Set
\[
 A[g]=K*g,\quad b[g]=b_0*g,\quad c[g]=c_\lambda*g,\quad
 U_\lambda[g]=|\cdot|^{2-\nu}*g,\quad U[g]=|\cdot|^{-1}*g .
\]
Thus \(\tr A[g]=U_\lambda[g]/(4\pi)\), and
\(U_\lambda[g]\le\|g\|_1+U[g]\) for \(g\ge0\).
We consider Villani's \(H\)-solutions \cite{V} on \([0,T_*)\) of
\begin{equation}\label{eq:land}
 \partial_t f=\Div(A[f]\nabla f-f b[f])
\end{equation}
with
\begin{equation}\label{data}
 f_0\ge0,\qquad \int f_0(m^2+|\log f_0|)\dd v<\infty .
\end{equation}
All statements below use the time representative specified in
Section~\ref{weaksec}. The Coulomb potential corresponds to \(\lambda=0\).

\subsection{Main results}
Write \(P_s=e^{s\Delta}\) for heat flow in velocity with kernel
\(p_s(v)=(4\pi s)^{-3/2}e^{-|v|^2/(4s)}\). Set
\(\HH(g)=\int g\log g\) and
\(\GG_s(g)=\HH(g)-\HH(P_sg)\), with \(0\log0=0\).
The loss \(\GG_s\) is finite under \eqref{data} at every scale \(s>0\).
For a probability density it equals the mutual information between
\(X+Z_s\) and \(Z_s\), where \(X\) has density \(g\) and \(Z_s\) is an
independent centered Gaussian with covariance \(2sI\). Indeed
the conditional density given \(Z_s=y\) is \(g(\cdot-y)\).

\begin{theorem}[Entropy loss at a fixed scale]\label{fixed}
For every \(H\)-solution of \eqref{eq:land} with \eqref{data} and
every \(s>0\), the function \(t\mapsto\GG_s(f(t))\) is nonincreasing
on \([0,T_*)\).
\end{theorem}

For \(g\ge0\) integrable let \(I(g)=4\int|\nabla\sqrt g|^2\), with
value \(+\infty\) if \(\sqrt g\notin H^1\). Passing to the limit in
\(\GG_s/s\) gives a weak-solution version of the monotonicity in
\cite{GS}.

\begin{corollary}\label{fisher}
Under the assumptions of Theorem~\ref{fixed}, \(I(f(t))\) is
nonincreasing as a function with values in \([0,\infty]\).
\end{corollary}

The corollary alone gives no finite bound when \(I(f_0)=\infty\).
We instead average the loss at fixed \(s\) over earlier times. Its
decay as \(s\downarrow0\) gives more than the half derivative of
\(\sqrt f\) that would put \(f\) at the critical exponent \(3/2\).

\begin{theorem}[Local regularity]\label{A}
Under the assumptions of Theorem~\ref{fixed}, for \(0<\tau<T<T_*\)
and \(0\le\beta<2/\nu\),
\[
 \sup_{\tau\le t\le T}\|\sqrt{f(t)}\|_{H^\beta(\R^3)}<\infty .
\]
The solution has a classical representative on \((0,T_*)\times\R^3\).
All its velocity derivatives and their first two time derivatives are
locally continuous.
\end{theorem}

The ellipticity constant in the local argument deteriorates as the
ball grows. We control the remaining velocities by adapting Xu's
exterior iteration \cite{Xu} to a moving cutoff.

\begin{theorem}[Global bound in velocity]\label{main}
Under the assumptions of Theorem~\ref{fixed}, for \(0<\tau<T<T_*\),
\[
 \sup_{\tau\le t\le T}\|f(t)\|_{L^\infty(\R^3)}<\infty .
\]
\end{theorem}

For \(\lambda>0\) this bound uses the energy-tail modulus
\eqref{tails} of the given solution. A bound on the second moment alone
does not give a common modulus for a family of data. For \(\lambda=0\),
Theorem~\ref{uniform} removes this dependence by restarting at positive
time and using \cite{F,Xu}. None of the preceding statements requires
a moment above order two or an approximation property of the solution.
For the other potentials a comparable restart argument would require
a uniform estimate for the corresponding smooth flows and a stability
theorem in the same normalization.

Higher time derivatives pose a separate problem. The coefficients
at one velocity depend on the density at all velocities. A local
estimate for a derivative of \(f\) can grow too fast at infinity to
justify differentiating the convolution. The next theorem uses the
density at a single later time as an integrable bound.

\begin{theorem}[Pointwise bounds for time derivatives]\label{timeprop}
Let \(f\) be an \(H\)-solution of \eqref{eq:land} satisfying
\eqref{data}. Its classical representative belongs to
\(C^\infty((0,T_*)\times\R^3)\). For every
\(0<\tau<T<t_+<T_*\) and every integer \(j\ge0\), there exists
\(C_j=C_j(f,\gamma,\tau,T,t_+)<\infty\) such that
\[
 \sup_{\tau\le t\le T}|\partial_t^j f(t,v)|
 \le C_j f(t_+,v) \qquad\text{for every }v\in\R^3 .
\]
\end{theorem}

The comparison is at the same velocity on both sides. In particular,
for every measurable set \(E\subset\R^3\),
\[
 \int_E m(v)^2\sup_{\tau\le t\le T}|\partial_t^j f(t,v)|\dd v
 \le C_j\int_E m(v)^2 f(t_+,v)\dd v .
\]
Taking \(E=\{|v|>R\}\) controls the entire tail of each derivative.
The constant may deteriorate as \(t_+\downarrow T\).

\paragraph{Relation to earlier estimates.}
For the Coulomb kernel, Golse, Gualdani, Imbert and Vasseur
\cite{GGIV} bounded the size of the set of singular times for
solutions obtained by approximation. Golse, Imbert, Ji and Vasseur
\cite{GIJV} proved partial regularity in time and velocity for a class
of suitable solutions throughout the very soft range.
Desvillettes, He and Jiang \cite{DHJ} gave a monotonicity formula
involving relative entropy and the homogeneous \(H^1\) seminorm in the Coulomb case.
For conditional estimates under Prodi--Serrin type hypotheses see
Alonso, Bagland, Desvillettes and Lods \cite{ABDL}.

Guillen and Silvestre \cite{GS} established monotonicity of Fisher
information and global classical solvability for regular data.
Ji \cite{Ji} sharpened the angular inequality in their argument.
Several results construct a regular solution under additional
integrability assumptions. Golding, Gualdani and Loher \cite{GGL}
treat weighted data, including the critical exponent \(3/2\).
For the Coulomb kernel, Desvillettes, Golding, Gualdani and
Loher \cite[Theorem 1]{DGGL} assume a moment of order eighteen.
Ji \cite[Theorem 1.5]{Ji2} constructs a smooth solution with a moment
of order \(2-\gamma\) on the initial data. Goel \cite[Theorem 6.2(b)]{Goel2}
also obtains Fisher information estimates for solutions constructed
from rough data with a moment of order \(2-\gamma\).

Weak--strong uniqueness can sometimes identify a given weak solution
with a regular one. Tabary \cite[Theorem 1.1]{Tab} does this by
relative entropy under moment hypotheses on the weak solution and
growth and regularity hypotheses on logarithmic derivatives of a
strong solution. For Coulomb interactions, Gualdani and Sun
\cite{GSu} prove uniqueness in a weighted \(C_tL^{3/2}_v\) class
with a weighted gradient bound. Neither comparison is assumed here.
In particular our local smoothing argument starts from \eqref{data}
without selecting a second solution.

Two recent estimates are particularly relevant. Xu
\cite[Theorem 1.1]{Xu} proved a macroscopic supremum bound for smooth,
rapidly decreasing solutions in the Coulomb case. We adapt Xu's mixed
Nash inequality and truncated entropy calculation to the exterior
region. Goel \cite[Theorems 1.2 and 4.1]{Goel} proved entropy equality
for \(H\)-solutions by Gaussian convolution and rotations of the relative
velocity. For a related commutation property with different kernels,
see Duong and He \cite{DH}. The estimates in
\cite[Proposition 4.2(a),(c)]{Goel} control two convolved fields up to
a constant. To compare entropy losses at a fixed scale, we need their
pairing to be bounded by the original dissipation with constant one.
Proposition~\ref{contract} gives this bound.

\paragraph{Guide to the proof.}
Sections~\ref{pairsec} and~\ref{entsec} compare the entropy of the
solution with that of its Gaussian convolution. The resulting
monotonicity turns the time averages in Section~\ref{gainsec} into
pointwise estimates. These suffice for local regularity in
Section~\ref{locsec}. Sections~\ref{truncsec} and~\ref{nashsec} then
bound the solution at large velocities. Only at this stage do we
estimate higher time derivatives in Section~\ref{timesec}.
Section~\ref{extra} treats the quantitative Coulomb bound separately.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\ \midrule
\(\nu=|\gamma|,\ \lambda=3-\nu\) & Singularity exponent and distance from the Coulomb case\\
\(P_s,\ \PP_s,\ H_u\) & Heat flow on one particle, two particles and the sphere\\
\(F,\ S,\ \D\) & Pair density, score and entropy dissipation\\
\(\mathcal I(t),\ N\) & \(1+I_{-3}(f(t))\) in Section~\ref{entsec} and the cap parameter in Section~\ref{gainsec}\\
\(G,\ W_\alpha,\ w_N\) & Ellipticity matrix, power weight and capped weight\\
\(W,\ P,\ L(t)\) & Exterior weight \(m^{3/2}\), its square root and moving radius\\
\(F_k,\ g_k,\ h_k,\ \psi_k\) & Four upper-level truncations in Section~\ref{truncsec}\\
\(B_{p,k},\ E_{p,k}\) & Dissipation and entropy for the weighted truncation\\
\(d,\ r_x,\ D_x\) & Transverse scale, radial scale and \(\operatorname{diag}(r_x,d,d)\) in Section~\ref{timesec}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Weak formulation and preliminary estimates}\label{weaksec}
We use \cite[Definition 3.1]{GIJV} with the time normalization above.
For mass \(M>0\), \(M^{-1}f(t/M,v)\) solves the same equation
with unit mass. Both entropy loss and Fisher information scale linearly
with mass. We work at mass one, the zero-mass case being immediate. Integrals without a specified domain are over the
full Euclidean spaces of the indicated variables. Subscripts \(v,w\)
denote evaluation and \(F(v,w)=f_v f_w\).
Write \(S=\nabla\log f=2\nabla\sqrt f/\sqrt f\) on \(\{f>0\}\) and
zero elsewhere. Quadratic expressions with a zero density are assigned
value zero. For a nonnegative matrix \(M\), set \(|u|_M^2=u^TMu\).
The dissipation is
\[
 \D(f)=\tfrac12\iint F |S_v-S_w|^2_{K(v-w)}\dd v\dd w .
\]
Before individual derivatives are available, the field
\(\sqrt{F}\sqrt{K(v-w)}(S_v-S_w)\) is understood weakly as
\(2\sqrt{K(v-w)}(\nabla_v-\nabla_w)\sqrt F\) off the diagonal.
The kernels and scores in the weak equation are paired through this
expression.
The solution is nonnegative and distributionally continuous with trace \(f_0\), obeys
the conservation laws for mass, momentum and energy and
\(\HH(f(t))\le\HH(f_0)\) almost everywhere, and has
\(\int_0^T\D(f(t))\dd t<\infty\) for each \(T<T_*\).
Its equation for compactly supported smooth tests is
\begin{equation}\label{weak}
 \frac{d}{dt}\int f\phi
 =-\tfrac12\iint F(S_v-S_w)^TK(v-w)
                (\nabla\phi_v-\nabla\phi_w)\dd v\dd w .
\end{equation}
Here and below a time-dependent test contributes \(\int f\partial_t\phi\)
as well. Desvillettes' entropy dissipation estimate \cite[Theorems 1 and 3]{D}
gives the weak derivatives used in this notation and
\begin{equation}\label{base}
 I_{-3}:=\int m^{-3}f|S|^2\le C(1+\D(f)),\qquad
 \int m^{-9}f^3\le C(1+I_{-3})^3 .
\end{equation}
Here \(|z|^{2-\nu}\ge\min(1,|z|^{-1})\). Appendix~\ref{appbase}
gives a direct proof of the first inequality for the projected weak
derivatives above. The second estimate follows by applying Sobolev to \(m^{-3/2}\sqrt f\).
Unless otherwise indicated, constants in the preliminary estimates
depend only on the fixed exponent, the conserved quantities and the initial entropy bound.
The absolute entropy bound follows from \eqref{data} and the energy by
splitting at \(f=e^{-m^2}\).

We specify the time representative because the estimates below compare
entropies at prescribed times. Distributional continuity and positivity
at almost every time give a nonnegative Radon measure at each time.
Test \eqref{weak} with
\(1\) and \(|v|^2\) multiplied by smooth radial cutoffs equal to one on
\(B_R\) and zero outside \(B_{2R}\), chosen increasing to one.
The Hessians are uniformly bounded for \(R\ge1\). For either test \(\phi_R\), the integral
\(\iint F|\nabla\phi_R(v)-\nabla\phi_R(w)|_{K(v-w)}^2\) is at most \(C\iint F|v-w|^{4-\nu}\), and tends to zero by dominated convergence,
since \(K(v-w)(v-w)=0\). Cauchy--Schwarz in time now shows that the
cutoff integrals converge uniformly on \([0,T]\) to the initial mass
and energy, respectively. This proves narrow continuity and
\begin{equation}\label{tails}
 \eta(L):=\sup_{0\le t\le T}\int_{\{m\ge L\}}m^2 f(t)\longrightarrow0 .
\end{equation}
The entropy bound extends to every time by lower semicontinuity
relative to a Gaussian and continuity of energy. In particular the
representative has a density at every time. The same cutoff argument
for linear tests gives conservation of momentum at every time.

We next record the ellipticity contributed by velocities where the
density is bounded. Set
\[
 G(v)=m^{2-\nu}I-m^{-\nu}v\otimes v .
\]
For some \(B\ge2,\ k_0\ge2,\ c>0\) independent of time,
\begin{equation}\label{ell}
 A[f\one_{\{|w|\le B,\, f\le k_0\}}](v)\ge cG(v).
\end{equation}
Indeed choose \(B\) large by energy and then \(k_0\) large by
\(\int f\log_+ f\) so the retained mass is at least \(1/2\).
Its covariance about its center of mass has a uniform lower bound
in every direction, since a slab of width \(h\) in the ball contains
at most \(C B^2 k_0h\) mass. Expanding about that center gives a lower
bound \(c(1+|\xi\times v|^2)\) for the integral of
\(|\xi\times(v-w)|^2\) against this density for every unit \(\xi\).
Use \(|v-w|\le C_B m(v)\) in the denominator.

\section{Heat flow at a fixed scale}\label{pairsec}
Use orthogonal coordinates
\[
 c=(v+w)/\sqrt2,\quad z=(v-w)/\sqrt2,\quad r=|z|,
 \quad X=z\times\nabla_z,\quad a(r)=r^{-\nu}.
\]
The three components of \(X\) generate rotations. In particular
\(|Xg|=|\nabla_{\Sph}g|\) on each sphere. If
\(\Phi=\phi(v)+\phi(w)\), then
\begin{equation}\label{rot}
 \D(f)=\kappa\int a\frac{|XF|^2}{F},\qquad
 \frac{d}{dt}\int f\phi=-\kappa\int a\, XF\cdot X\Phi,\qquad
 \kappa=\frac{2}{8\pi\,2^{\nu/2}} .
\end{equation}
Indeed \(X=\frac12(v-w)\times(\nabla_v-\nabla_w)\).
Let \(\PP_s\) denote heat flow on both particles, so
\(F_s=\PP_sF=(P_s f)\otimes(P_s f)\). It acts on \(c\) and \(z\)
independently. The two terms that must be paired in the time derivative
of \(\HH(P_s f)\) are formally \(\PP_s(aXF)\) and \(XF_s/F_s\).
The weight \(a\) is singular at particle coincidence. We truncate
the input of the first convolution and define its limit by the
weighted norm estimate in Proposition~\ref{contract}.

\subsection{Two angular decay rates}
Write \(H_u=\exp(u\Delta_{\Sph})\), with normalized area measure
\(\sigma\), and \(I_\sigma(g)=4\int|\nabla_{\Sph}\sqrt g|^2\dd\sigma\).
Ji's bound \cite[Theorem 1.1]{Ji} gives the first rate below.
At small times we need a bound with prefactor one. At large times
we need the rate twelve to cancel the exponential in the change of
radial dimension below. We derive the two bounds together.

\begin{lemma}\label{ang}
If \(g\ge0\) is even on \(\Sph\) and has finite Fisher information, then
\begin{equation}\label{angdec}
 I_\sigma(H_ug)\le q(u) I_\sigma(g),\qquad
 q(u)=\min\{e^{-11u},(9/5)e^{-12u}\},\qquad u\ge0 .
\end{equation}
\end{lemma}
\begin{proof}
We can assume that \(g\) is smooth and positive. The general case follows
by approximating \(\sqrt g\) in \(H^1\) by smooth positive even functions
and squaring. All derivatives in this proof are intrinsic and integrals on the sphere
use \(\sigma\).
Set \(h=\sqrt{H_ug}\), \(J=I_\sigma(H_ug)\), \(E=\int|\nabla h|^2\),
and \(L=\nabla^2h-\tfrac12(\Delta h)I\).
Unless \(g\) is constant, \(x=\int(\Delta h)^2/E\ge6\), since the
first nonconstant even harmonics have eigenvalue six. The integrated
Bochner identity gives \(\int|L|^2=(x/2-1)E\). Since
\(\partial_u h=\Delta h+|\nabla h|^2/h\), integration by parts gives
\begin{align*}
 -J'/8&=\int(\Delta h)^2+\int\Delta h\,|\nabla h|^2/h,\\
 \int\Delta h\,|\nabla h|^2/h
 &=-\int L(\nabla h,\nabla h)/h+\tfrac12\int|\nabla h|^4/h^2 .
\end{align*}
For the second line, move the trace term back to the left after
integrating by parts. As \(L\) is trace free in two dimensions,
its operator norm is \(|L|/\sqrt2\) in terms of its Hilbert--Schmidt
norm. Completing the square bounds the second line below by
\(-\tfrac14\int |L|^2\). Thus
\[
 -J'/(2J)\ge 7x/8+1/4\ge 11/2 .
\]
For large \(u\), put \(M=\|\nabla\log h\|_\infty\) and instead use
Cauchy--Schwarz in the second line. When \(M\le1\) this yields
\[
 -J'/(2J)\ge x-M\sqrt{x/4-1/2}\ge6-M .
\]

The heat kernel estimate in Appendix~\ref{constants} gives
\(2M\le11e^{-6u}\) for \(u\ge2/5\).
In particular \(M\le(11/2)e^{-12/5}<1/2\) there.
Combining the two differential inequalities, the loss in \(\log J\)
relative to rate twelve is at most
\(2/5+(11/6)e^{-12/5}<\log(9/5)\), as asserted.
\end{proof}

\subsection{The radial calculation}
Let \((R_s)_{s\ge0}\) start at \(r>0\) with generator
\(\partial_{rr}+(n-1)r^{-1}\partial_r\), and write \(\E_n\)
for expectation. Define \(u_s=\int_0^s R_\ell^{-2}\dd\ell\).
Here \(n\) is a dimension parameter, possibly nonintegral, with \(n>2\).

\begin{lemma}\label{rad}
For all \(s,r>0\),
\begin{equation}\label{radest}
 \E_3\left[\left\{(R_s/r)^3+(r/R_s)^3\right\}q(u_s)\right]\le2 .
\end{equation}
Each of the two weighted expectations, with factor \(q(u_s)\),
tends to one as \(s\downarrow0\).
Both conclusions hold with the two powers \(3\) replaced by \(\nu\).
\end{lemma}
\begin{proof}
We use two elementary identities for radial diffusion. If \(n+2k>2\),
then for any nonnegative path functional \(\Psi\) up to time \(s\),
\begin{equation}\label{bessel}
 \E_n[(R_s/r)^k e^{-k(k+n-2)u_s}\Psi]=\E_{n+2k}\Psi .
\end{equation}
Indeed \(\mathrm dR=\sqrt2\dd B+(n-1)R^{-1}\dd s\). It\^o's formula for
\(\log R\) identifies the factor with the stochastic exponential for
the drift change \(2k/R\). Stop upon exiting \((1/L,L)\) and restrict
the functional to paths staying in this interval, with \(L>\max(r,1/r)\).
On the stopped interval the integrand in the stochastic exponential
is bounded. Girsanov's theorem
and monotone convergence prove \eqref{bessel}, since neither diffusion
hits zero or explodes. At the exit time stopped at \(s\), the expectations
of \(R^{2-n}\) and \(R^2\) are respectively \(r^{2-n}\) and at most
\(r^2+2ns\), by It\^o's formula. They bound the probabilities of
exit through either endpoint by quantities tending to zero. Removing
the stopping also gives \(\E_n R_s^2=r^2+2ns\), since the stochastic
integral in the equation for \(R^2\) is square integrable by the
preceding moment bound and Fatou's lemma.

With \(x=s/r^2\), for \(0<\xi<n-2\) one has
\begin{equation}\label{negmom}
 \E_n[(r/R_s)^\xi]\le (1+2(n-2-\xi)x)^{-\xi/2}.
\end{equation}
The function \(V(t,y)=(y^2+2(n-2-\xi)t)^{-\xi/2}\) is a supersolution of the
radial heat equation. Indeed, with \(B=y^2+2(n-2-\xi)t\),
\[
 (\partial_t-\partial_{yy}-(n-1)y^{-1}\partial_y)V
 =2t\xi(\xi+2)(n-2-\xi)V/B^2\ge0.
\]
Apply It\^o's formula to \(V(s-\ell,R_\ell)\), stop as above and use Fatou's lemma.

By \eqref{bessel} with \(n=k=3\), the left side of \eqref{radest} equals
\[
 \E_9\big[(1+(r/R_s)^6)\min(e^{u_s},9/5)\big].
\]
For \(x\ge1\), \eqref{negmom} bounds this by
\((9/5)[1+(1+2x)^{-3}]<2\). For \(x\le1\), use \(e^{u_s}\)
and change dimension again with \(k=-\alpha_0\),
\(\alpha_0=(7-\sqrt{45})/2\in(0,0.15)\), so that
\(\alpha_0(7-\alpha_0)=1\). In dimension \(n'=9-2\alpha_0\) we have to
bound \(\E_{n'}[(R_s/r)^{\alpha_0}+(r/R_s)^{6-\alpha_0}]\).
Concavity and \eqref{negmom} give the upper bound
\[
 (1+2n'x)^{\alpha_0/2}+
 (1+2(1-\alpha_0)x)^{-(6-\alpha_0)/2}.
\]
On \([0,2/5]\) the first term is at most \(1+1.35x\).
The second is convex, equals one at zero and is less than \(0.23\)
at \(2/5\), so lies below \(1-1.9x\) there. On \([2/5,1]\) the
terms are at most \(19^{0.075}<1.25\) and \(0.23\).
Finally Fatou's lemma gives a lower limit of at least one for each
expectation in \eqref{radest}. For \(y>0\) we have
\(y^\nu+y^{-\nu}\le y^3+y^{-3}\) by monotonicity of \(\cosh\) on
\([0,\infty)\). The same upper bound for the sum and Fatou's lower
bounds on its two terms give both limits also for \(\nu\).
\end{proof}

\subsection{The contraction}
We first identify the three heat convolutions that enter the estimate.
Write \(\dd\mu=\dd c\,4\pi r^2\dd r\), and
\(g_{c,r}(\omega)=F(c,r\omega)\). Particle exchange makes \(g_{c,r}\)
even. For \(\D(f)<\infty\), slicing on annuli in \eqref{rot} gives
\(\int a(r)I_\sigma(g_{c,r})\dd\mu=\D(f)/\kappa\).
Start independent diffusions \(C\) and \(R\) at \(c,r\) with
generators \(\Delta_c\) and \(\partial_{rr}+2r^{-1}\partial_r\).
Give the starting points measure \(\mu\), and set \(h=H_{u_s}g_{c,r}\).

\begin{lemma}[Conditioning on the center and radius]\label{disint}
The endpoint \((C_s,R_s)\) has measure \(\mu\). Let \(\mathcal E\)
denote the conditional probability average over paths and starting
points given this endpoint. If \(f\) is a probability density and
\(\D(f)<\infty\), then, at almost every endpoint and final angle,
\begin{equation}\label{disforms}
 F_s=\mathcal E h,\qquad XF_s=\mathcal E Xh,\qquad
 \PP_s(\one_{\{r>\epsilon\}}a XF)
 =\mathcal E[\one_{\{r>\epsilon\}}a(r) Xh]\quad(\epsilon>0).
\end{equation}
\end{lemma}
\begin{proof}
Let \(\Theta\) be an independent spherical Brownian motion with
generator \(\Delta_{\Sph}\). The process \(R_\ell\Theta(u_\ell)\)
has generator \(\partial_{rr}+2r^{-1}\partial_r+
r^{-2}\Delta_{\Sph}=\Delta_z\), by It\^o's formula stopped on
annuli. The non-hitting argument in Lemma~\ref{rad} removes the stops.
Starting with uniform angle and using invariance of Lebesgue measure
under heat flow proves the endpoint assertion. In particular, the
endpoint measure is sigma-finite and admits the indicated disintegration.
For a nonnegative compact test \(\varphi\), self-adjointness of \(H_u\)
in the angular variable gives
\[
 \int F_s\varphi\dd c'\dd z'
 =\int\dd\mu\ \E\!\int_{\Sph}
 h(\omega')\varphi(C_s,R_s\omega')\dd\sigma(\omega').
\]
Here the expectation includes the independent center path. Conditioning
proves the first identity. The same formula applies to signed
integrable inputs by taking positive and negative parts. In particular,
\(\int_{r>\epsilon}a|XF|\le a(\epsilon)^{1/2}(\D(f)/\kappa)^{1/2}\)
by Cauchy--Schwarz. Commuting \(X\) with spherical heat flow on each
starting sphere gives the last identity.

For the middle identity we first check integrability at the endpoint.
Lemmas~\ref{ang} and~\ref{rad} give
\[
 \int\dd\mu\ \E\,[a(R_s)I_\sigma(h)]
 \le 2\int a(r)I_\sigma(g_{c,r})\dd\mu.
\]
Since \(\int\dd\mu\,\E\int h\dd\sigma=1\), Cauchy--Schwarz makes
\(Xh\) integrable wherever \(R_s\) stays in a compact subinterval of
\((0,\infty)\). We may therefore test the first identity against angular
derivatives on these annuli and use skew-adjointness of the rotations.
This gives \(XF_s=\mathcal E Xh\) there and hence almost everywhere.
\end{proof}

We now estimate the two fields in the pairing jointly. All norms in the
next proposition use Lebesgue measure on the six velocity variables.
\begin{prop}\label{contract}
Let \(f\) be a probability density satisfying \eqref{data} with
\(\D(f)<\infty\). Define
\[
 J_s=\lim_{\epsilon\downarrow0}J_s^\epsilon,
 \quad U_s=\frac{J_s}{\sqrt{aF_s}},\quad
 V_s=\frac{\sqrt a\,XF_s}{\sqrt{F_s}},\quad
 V_0=\frac{\sqrt a\,XF}{\sqrt F}.
\]
Here \(J_s^\epsilon=\PP_s(\one_{\{r>\epsilon\}}a XF)\), and its limit
is taken in \(L^2((aF_s)^{-1})\). Then
\begin{equation}\label{contracted}
 \tfrac12(\|U_s\|_2^2+\|V_s\|_2^2)\le\|V_0\|_2^2,\qquad
 U_s,V_s\longrightarrow V_0\quad\text{strongly in }L^2
 \quad(s\downarrow0).
\end{equation}
In particular \(\kappa\int J_s\cdot X\log F_s\le\D(f)\).
\end{prop}
\begin{proof}
Apply Lemma~\ref{disint} with the notation above.
For a scalar path weight \(B\), conditional Cauchy--Schwarz gives
\[
 |\mathcal E(B Xh)|^2\le
 (\mathcal E h)\mathcal E(B^2 |Xh|^2/h).
\]
Take \(B=\one_{\{r>\epsilon\}}a(r)\) and \(B=1\), respectively. After integration in
the endpoint and angle we obtain
\begin{align}
 \int\frac{|J_s^\epsilon|^2}{a F_s}
 &\le\int dc\,4\pi r^2dr\ \E_3\left[
  \one_{\{r>\epsilon\}}\frac{a(r)^2}{a(R_s)} I_\sigma(h)\right],
 \label{uineq}\\
 \int\frac{a |XF_s|^2}{F_s}
 &\le\int dc\,4\pi r^2dr\ \E_3\left[a(R_s) I_\sigma(h)\right].
 \label{vineq}
\end{align}
These inequalities follow first on sets of finite measure by
disintegration and then by exhaustion.
The first inequality also holds for differences of truncations with
the corresponding starting shell in place of \(r>\epsilon\).
Divide each weight by \(a(r)\). The resulting factors are precisely
\((R_s/r)^\nu\) and \((r/R_s)^\nu\). Lemmas~\ref{ang} and \ref{rad} bound
the sum by \(2\int dc\,4\pi r^2dr\,a(r)I_\sigma(g_{c,r})=2\|V_0\|_2^2\).
On shrinking shells the analogous integral tends to zero. This proves
existence of \(J_s\) and the norm bound, without any assumption that
\(aXF\) is integrable at the diagonal.

For strong convergence, each separate squared norm has upper limit at
most \(\|V_0\|_2^2\) by the last assertion of Lemma~\ref{rad} and dominated
convergence in the bounds. Moreover \(J_s\to a XF\) in distributions
away from \(r=0\). Indeed this holds for a fixed input truncation by
the approximate identity property. If \(\varphi\) is supported on
a compact endpoint annulus off the diagonal, the shell bound from
\eqref{uineq} gives
\[
 |\langle J_s-J_s^\epsilon,\varphi\rangle|
 \le \sqrt2\,\|\one_{\{r\le\epsilon\}}V_0\|_2
             \|\sqrt{a F_s}\,\varphi\|_2
 \le C_\varphi\|\one_{\{r\le\epsilon\}}V_0\|_2 .
\]
The last constant is independent of \(s\) since \(F_s\) has unit
mass and \(a\) is bounded on the support of the test. Also \(XF_s\to XF\) in distributions and
\(\sqrt{F_s}\to\sqrt F\) strongly in \(L^2\).
If \(U_*,V_*\) are subsequential weak limits, then locally off
the diagonal
\[
 \sqrt F U_*=\lim_{s\downarrow0}J_s/\sqrt a
    =\sqrt a\, XF
    =\lim_{s\downarrow0}\sqrt a\, XF_s=\sqrt F V_*
\]
in distributions along that subsequence. In both products it is the
strong convergence of \(\sqrt{F_s}\) that permits passage to the
limit. Division on \(\{F>0\}\) identifies both limits with \(V_0\).
This set already accounts for the entire limiting norm bound.
Weak limits therefore vanish on the complement, and convergence is
strong. The final inequality follows by pairing \(U_s\) with \(V_s\).
\end{proof}

\section{Entropy identities along the given solution}\label{entsec}
For \(s>0\) abbreviate \(f_s=P_s f\), acting only on velocity.
All estimates in this section hold on a fixed \([0,T]\) with \(T<T_*\). By
\eqref{contracted}, \(U_s,V_s\to V_0\) strongly also in \(L^2\) of
time and the two velocities, by dominated convergence.

The first identity below is Goel's entropy equality for the Landau
equation \cite[Theorem 4.1]{Goel}. We rederive it to keep the same
time representative in the two identities. The extra assertion at
each fixed scale follows from the constant one in \eqref{contracted}.

\begin{prop}\label{mono}
For every \(0\le t_1<t_2\le T\) and \(s>0\),
\begin{align}
 \HH(f(t_2))-\HH(f(t_1))&=-\int_{t_1}^{t_2}\D(f(t))\dd t,\label{heq}\\
 0\le\GG_s(f(t_2))&\le\GG_s(f(t_1)).\label{mon}
\end{align}
\end{prop}
\begin{proof}
For \(\phi\in C^\infty_c\) the weak equation of \(f_s\) is
\begin{equation}\label{smweak}
 \frac{d}{dt}\int f_s\phi=-\kappa\int J_s\cdot X\Phi .
\end{equation}
To test \eqref{rot} with \(P_s\phi\), first multiply it by the
cutoffs used for \eqref{tails}. The Hessians stay uniformly bounded,
so the squared test factor against \(F\) is dominated by
\(CF|v-w|^{4-\nu}\). This function is integrable in time and both
velocities by energy. Cauchy--Schwarz with \(\int_0^T\D\) removes
the cutoff, including the time endpoints by finite mass.
Now \((P_s\phi)_v+(P_s\phi)_w=\PP_s\Phi\), and \(X\) commutes with
\(\PP_s\) by rotational invariance. With \(r>\epsilon\) on the input
we can move the convolution to the other factor by Fubini, since
\[
 |X\Phi|\le C\min(r^2,r),\qquad
 \int_{r>\epsilon}(1+r)a|XF|
 \le \|V_0\|_2\left(\int_{r>\epsilon}(1+r)^2 aF\right)^{1/2}<\infty .
\]
Indeed the heat average of \(r\) is at most \(r+C\sqrt{s}\).
The bound on \(X\Phi\) holds also for \(X\PP_s\Phi\), by bounded
first and second derivatives of \(P_s\phi\). Thus
\(a|X\Phi|^2\) and \(a|X\PP_s\Phi|^2\) are bounded.
The input error tends to zero by Cauchy--Schwarz with
\(\one_{\{r\le\epsilon\}}V_0\), and the output error tends to zero
by \eqref{uineq} for the omitted shell. These arguments also apply
after time integration and prove \eqref{smweak}.

For \(\chi\in C^\infty_c\), let \(L_s=\log f_s\) and
\[
 W_{s,\chi}=\sqrt{aF_s}\,X[(\chi L_s)_v+(\chi L_s)_w].
\]
At fixed \(s\), \(f_s\) is bounded below on compact sets uniformly
in time by the mass in a fixed ball. It is absolutely continuous
in time with values in \(C^j\) on each compact set for every finite
\(j\). Indeed testing \eqref{weak} against derivatives of translates
of the heat kernel bounds the time derivatives there by
\(C_{j,s}\sqrt{\D(f)}\), using the bounded Hessians of the tests.
By density there is a common set of full measure in time on which
\eqref{smweak} holds for every compact smooth test. Indeed the
functional on the right is continuous in the \(C^2\) norm on each
fixed support by the bound on \(a|X\Phi|^2\).
At such a time the derivative of \(f_s(\log f_s-1)\) is
\(L_s\partial_t f_s\). We may use \(\chi L_s\) as a spatial test
at that time and integrate to obtain
\begin{equation}\label{locsm}
 \left[\int\chi f_s(L_s-1)\right]_{t_1}^{t_2}
 =-\kappa\int_{t_1}^{t_2}\!\int U_s\cdot W_{s,\chi}\dd t .
\end{equation}
 
Take \(\chi\) equal to one on \(B_R\), vanishing off \(B_{2R}\),
with gradient bounded by \(C/R\), and let \(R\to\infty\).
For a scalar field \(\psi\), one has
\begin{equation}\label{single}
 \int a F_s|X(\psi_v+\psi_w)|^2
 \le C\int U_\lambda[f_s] f_s|\nabla\psi|^2 .
\end{equation}
Here \(U_\lambda[f_s]\le C_s\), \(|L_s|\le C_s m^2\), and
\(\int f_s|\nabla L_s|^2\le 3/(2s)\) by convolution and
Cauchy--Schwarz. With \(\psi=(1-\chi)L_s\), the cutoff derivative
term in \eqref{single} is bounded by \(C_s\int_{|v|>R}m^2 f_s\).
Thus \(W_{s,\chi}\to V_s\) in space-time \(L^2\), giving
\[
 [\HH(f_s)]_{t_1}^{t_2}=-\kappa\int_{t_1}^{t_2}\!\int U_s\cdot V_s\dd t .
\]
At each endpoint the entropies converge to those of \(f\) as
\(s\downarrow0\), by Jensen's inequality and lower semicontinuity
relative to a Gaussian. The strong limits in \eqref{contracted}
give \eqref{heq}. Subtracting the identities, we find
\[
 \GG_s(f(t_1))-\GG_s(f(t_2))
 =\int_{t_1}^{t_2}\big(\D(f)-\kappa\langle U_s,V_s\rangle\big)\dd t
 \ge \frac{\kappa}{2}\int_{t_1}^{t_2}\|U_s-V_s\|_2^2\dd t
\]
by \eqref{contracted}. This proves \eqref{mon}, since Jensen's
inequality gives \(\GG_s\ge0\).
\end{proof}

This proves Theorem~\ref{fixed}. To obtain Corollary~\ref{fisher},
we also need to vary the heat scale.

\begin{lemma}\label{debr}
For any probability density \(g\) satisfying \eqref{data},
\[
 \GG_s(g)=\int_0^s I(P_\rho g)\dd\rho,\qquad
 \GG_s(g)/s\,\nearrow\, I(g)\quad(s\downarrow0).
\]
\end{lemma}
\begin{proof}
Let \(g_\rho=P_\rho g\) and \(0<\rho_*<s\). Multiply
\(\partial_\rho g_\rho=\Delta g_\rho\) by \(\chi_R\log g_\rho\),
where \(\chi_R\) is the ball cutoff above. Then
\[
 \left[\int\chi_R g_\rho(\log g_\rho-1)\right]_{\rho_*}^{s}
 =-\int_{\rho_*}^s\!\int\chi_R\frac{|\nabla g_\rho|^2}{g_\rho}
   -\int_{\rho_*}^s\!\int \log g_\rho\,\nabla\chi_R\cdot\nabla g_\rho .
\]
On this interval \(I(g_\rho)\le3/(2\rho_*)\) and
\(|\log g_\rho|\le C_{\rho_*,s,g}m^2\). By Cauchy--Schwarz the last term
is bounded in absolute value by
\(C_{\rho_*,s,g}(\int_{\rho_*}^s\int_{|v|>R}m^2g_\rho)^{1/2}\to0\).
Let \(R\to\infty\), then \(\rho_*\downarrow0\), using entropy convergence
as in Proposition~\ref{mono}. This proves the first formula.
Cauchy--Schwarz applied to convolution gives
\(I(P_a h)\le I(h)\) by placing the derivative on \(h\) when
\(I(h)<\infty\). Thus \(I(P_\rho g)\) is nonincreasing in \(\rho\).
Lower semicontinuity of squared gradient norm under
\(\sqrt{P_\rho g}\to\sqrt g\) in \(L^2\) identifies its limit at zero
even when \(I(g)=\infty\). The averages have the same limit.
\end{proof}

Applying the lemma at each of the two times in \eqref{mon} proves
Corollary~\ref{fisher}.

\subsection{A local entropy identity}
To apply \eqref{heq} with increasing velocity weights, we first
estimate the error when a derivative falls on the weight. Fix a
time at which \(\mathcal I=\mathcal I(t):=1+I_{-3}(f(t))\) is finite.
For \(3/2\le\alpha<2\) choose
\(0<\epsilon_\alpha<\min\{1/24,(2-\alpha)/11\}\).
The following bounds hold for \(0<s\le1\)
and also with \(f_s\) replaced throughout by \(f\).
\begin{align}
 I_{-3}(f_s)&\le C \mathcal I,\qquad U[f_s](v)\le C m(v)^{1/2}\mathcal I^{1/2},
 \label{us}\\
 \int m^\alpha f_s(1+|\log f_s|^2)&\le C_\alpha \mathcal I^{3\epsilon_\alpha}.
 \label{logs}
\end{align}
Indeed, \(P_s(m^{-3})\le C m^{-3}\) by the polynomial weight inequality
\(m(v)\le\sqrt2 m(w)m(v-w)\), so weighted Cauchy--Schwarz for
\(\nabla f_s=P_s(fS)\) proves the first bound. For the second use Cauchy--Schwarz on \(B_1(v)\) and Hardy's inequality applied to
\(\sqrt{f_s}\) cut off on \(B_2(v)\). The local mass is at most
\(Cm(v)^{-2}\) by energy, and the local squared gradient integral
is at most \(Cm(v)^3 \mathcal I\). The remaining potential is at most one.
For \eqref{logs}, take \(\delta=\epsilon_\alpha\). Interpolating energy and the
second bound in \eqref{base} for \(f_s\) gives
\[
 \int m^{2-11\delta} f_s^{1+2\delta}
 \le\left(\int m^2 f_s\right)^{1-\delta}
     \left(\int m^{-9}f_s^3\right)^\delta\le C \mathcal I^{3\delta}.
\]
Here \(2-11\delta>\alpha\). This deals with \(f_s\ge1\). For \(f_s<1\)
split at \(\exp(-m^{(2-\alpha)/2})\), using energy above this level and
exponential decay below it.

For a scalar weight \(\chi\), define the vector
\(T_\chi(v)=\chi(v)S_v+\nabla\chi(v)\log f_v\) where \(f_v>0\),
with value zero elsewhere. The identity needed below is
\begin{equation}\label{weighted}
 \frac{d}{dt}\int\chi f(\log f-1)
 =-\tfrac12\iint F(S_v-S_w)^TK(v-w)(T_\chi(v)-T_\chi(w))\dd v\dd w
\end{equation}
in the absolutely continuous sense for smooth \(\chi\) constant
outside a compact set.

To prove it, linearity and \eqref{heq} reduce the problem to compact
\(\chi\). We pass to the limit in \eqref{locsm} in three steps.

\smallskip\noindent\emph{Endpoint entropies.}
The left side converges at both endpoints.
Indeed \(f_s\to f\) in \(L^1\), and the positive entropy parts are
uniformly integrable on compact sets by
\(f_s\log_+f_s\le P_s(f\log_+f)\). The majorants converge in
\(L^1\), and the negative part of \(x\log x\) is bounded on
\([0,\infty)\). Vitali's theorem applies on the support of \(\chi\).

\smallskip\noindent\emph{The field where \(F>0\).}
We first show
\begin{equation}\label{fieldnorm}
 \|W_{s,\chi}\|_2^2\le C_\chi(1+\D(f)).
\end{equation}
The part containing \(\nabla\chi\) is bounded in squared norm by
\(C_\chi\int_{\operatorname{supp}\nabla\chi} U_\lambda[f_s] f_s |\log f_s|^2\),
which suffices by \eqref{us}--\eqref{logs}. For the other part order
the pair by \(|v|\ge|w|\), and put \(S^s=\nabla L_s\). Write
\[
 \chi_v S^s_v-\chi_w S^s_w
 =\chi_v(S^s_v-S^s_w)+(\chi_v-\chi_w)S^s_w .
\]
The first contribution is bounded using \(\|V_s\|_2^2\).
In the second, \(w\) is in a fixed ball whenever the difference is
nonzero, and \(|\chi_v-\chi_w|^2|v-w|^{2-\nu}\le C_\chi\).
Thus its integral is bounded by the local Fisher integral in \(w\),
giving \eqref{fieldnorm}. This ordering avoids a derivative at the
distant velocity when only one particle is in the support.

For almost every time \(f\in W^{1,1}_{\rm loc}\) by \eqref{base}.
The heat convolutions of \(f\) and \(\nabla f\) converge at their
Lebesgue points. For the latter statement,
\(\int m^{-3/2}|\nabla f|\le I_{-3}^{1/2}\) controls the far part.
Thus on \(\{F>0\}\) off the diagonal, \(W_{s,\chi}\) has the expected
pointwise limit
\[
 W_\chi=\tfrac12\sqrt{aF}\,(v-w)\times(T_\chi(v)-T_\chi(w)).
\]
 Bound \eqref{fieldnorm} is integrable
in time. Almost everywhere convergence and boundedness in \(L^2\)
therefore give weak convergence in space-time \(L^2(\{F>0\})\)
by testing first on finite-measure sets. As \(U_s\to V_0\) strongly,
the pairing on this set tends to \(\int_{\{F>0\}} V_0\cdot W_\chi\).

\smallskip\noindent\emph{The vacuum set.}
We do not need convergence of the logarithmic derivatives there.
Since \(V_0=0\) on \(\{F=0\}\), with space-time norms over
\([t_1,t_2]\) we have
\[
 \left|\int_{t_1}^{t_2}\!\int_{\{F=0\}}U_s\cdot W_{s,\chi}\dd t\right|
 \le \|\one_{\{F=0\}}(U_s-V_0)\|_2\,\|W_{s,\chi}\|_2\longrightarrow0 .
\]
Returning from rotations to \(v,w\) by \eqref{rot} proves
\eqref{weighted}. The limiting product is in \(L^1\), which gives
absolute continuity on every closed interval under consideration.

\section{Weighted dissipation and a gain beyond the critical exponent}\label{gainsec}
The basic estimate \eqref{base} loses three velocity powers. We can
recover any weight \(m^\alpha\) with \(3/2\le\alpha<2\) away from the
initial time. This range is enough to approach the exponent \(2/\nu\).
The separate choice \(\alpha=3/2\) in the exterior iteration will be
explained by the two factors in \eqref{convert}.

\begin{prop}\label{wfi}
Let \(W_\alpha=m^\alpha\), \(3/2\le\alpha<2\). For every
\(0<\tau<T<T_*\),
\begin{equation}\label{wint}
 \int_\tau^T I_{W_\alpha}(t)\dd t<\infty,\qquad
 I_{W_\alpha}=\int W_\alpha f\, |S|_G^2 .
\end{equation}
\end{prop}
\begin{proof}
Let \(w_N=N\theta(W_\alpha/N)\), \(N\ge2\), where \(\theta\)
is smooth, nondecreasing, equal to the identity up to one and
constant from two onwards. Write \(w_N(v)=w_v\), \(w_N(w)=w_w\)
in this proof. Uniformly in \(N\),
\(w_N\asymp\min(W_\alpha,N)\) and
\(|\nabla w_N|\le Cw_N/m\). Define
\[
 I_{w_N}=\int w_N f |S|_G^2,\qquad
 D_{w_N}=\iint F\max(w_v,w_w)|S_v-S_w|_{K(v-w)}^2 .
\]
First we claim
\begin{equation}\label{icoercive}
 I_{w_N}\le C_0(D_{w_N}+I_{-3}).
\end{equation}
On \(|v|\le2B\) use the definition of \(I_{-3}\). For \(|v|>2B\)
apply \eqref{ell} and split \(S_v=(S_v-S_w)+S_w\). The error is at most
\[
 C\int_{|v|>2B}f_v w_v m_v^{2-\nu}\dd v
  \int_{|w|\le B} f_w|S_w|^2\dd w\le C I_{-3},
\]
where \(m_v=m(v)\) and \(\alpha+2-\nu<2\). For fixed \(N\),
\(D_{w_N}\le CN\D\), so all these quantities are integrable.

Apply \eqref{weighted} with \(\chi=w_N\). On \(m_v\ge m_w\) write
\(w_vS_v-w_wS_w=w_v(S_v-S_w)+(w_v-w_w)S_w\).
The first term gives \(D_{w_N}/2\) over all pairs. Young's inequality
bounds the absolute contribution of the second by
\(\varepsilon D_{w_N}+C_\varepsilon Q\), where
\[
 Q=\int f_w|S_w|^2
 \int_{m_v\ge m_w} f_v
  \frac{(w_v-w_w)^2}{w_v}|v-w|^{2-\nu}\dd v\dd w .
\]
For comparable \(m_v,m_w\), integrate the scalar weight derivative
between \(m_w\) and \(m_v\) and use \(|m_v-m_w|\le |v-w|\).
This gives \(Cw_w |v-w|^{4-\nu}m_w^{-2}\) for the expression
on the left below, and \(|v-w|\le3m_w\) in this region.
Otherwise \(w_v/w_w\le C(m_v/m_w)^\alpha\) and
\(|v-w|\ge m_v/2\). This gives
\[
 \frac{(w_v-w_w)^2}{w_v}|v-w|^{2-\nu}
 \le C w_w
 \begin{cases}
 m_w^{2-\nu},&m_w\le m_v\le2m_w,\\
 m_v^{\alpha+2-\nu}m_w^{-\alpha},&m_v>2m_w .
 \end{cases}
\]
Both upper bounds are at most \(Cw_w m_v^2m_w^{-\nu}\), since
\(\alpha<\nu\). The inner integral is thus at most
\(Cw_w m_w^{-\nu}\eta(m_w)\). As \(G(w)\ge m_w^{-\nu}I\), splitting
at \(m_w=L\) gives, for any \(L>1\),
\[
 Q\le C\eta(L)I_{w_N}+C_L I_{-3}.
\]
The logarithmic terms in \eqref{weighted} cost at most
\[
 \varepsilon D_{w_N}+
 C_\varepsilon\int f|\log f|^2 U_\lambda[f]\frac{|\nabla w_N|^2}{w_N}
 \le\varepsilon D_{w_N}+C_{\varepsilon,\alpha}(1+I_{-3}).
\]
Indeed \(|\nabla w_N|^2/w_N\le C m^{\alpha-2}\). Apply
\eqref{us}--\eqref{logs} with \(s=0\) and \(1/2+3\epsilon_\alpha<1\).

Writing \(\mathcal H_N=\int w_N f(\log f-1)\), we have shown
\begin{align*}
 \mathcal H_N'+(1/2-2\varepsilon)D_{w_N}
 &\le C_\varepsilon Q+C_{\varepsilon,\alpha}(1+I_{-3})\\
 &\le C_\varepsilon C\eta(L) I_{w_N}
       +C_{\varepsilon,\alpha,L}(1+I_{-3}).
\end{align*}
Choose \(\varepsilon=1/16\), then \(L\) large enough in \eqref{tails}
that \(C_\varepsilon C C_0\eta(L)\le1/8\).
By \eqref{icoercive} this gives
\(\mathcal H_N'+D_{w_N}/4\le C(1+I_{-3})\) independently of \(N\).
Choose \(t_0\in(0,\tau)\) with \(I_{-3}(t_0)<\infty\).
Equation \eqref{logs} bounds \(\mathcal H_N(t_0)\) from above, and its
small-density split and energy bound \(\mathcal H_N(T)\) from below.
Integrate and apply \eqref{icoercive}, then Fatou's lemma as
\(N\to\infty\), to get \eqref{wint}.
\end{proof}

We next use the earlier interval \([\tau/2,\tau]\) only. The
monotonicity in Theorem~\ref{fixed} then makes the bound independent
of the final time.

\begin{prop}\label{gain}
For \(0<\tau<T_*\), let \(\theta_\alpha=2/(2+\nu-\alpha)\).
For \(0<s\le1\) and \(3/2\le\alpha<2\),
\begin{equation}\label{finitegain}
 \sup_{\tau\le t<T_*}\GG_s(f(t))\le C_{\tau,f,\alpha}s^{\theta_\alpha}.
\end{equation}
In particular \(\sqrt f\) is uniformly bounded in \(H^\beta\) for
each \(0\le\beta<2/\nu\) on this time range, and \(f\) is uniformly
bounded in \(L^{16/9}\).
\end{prop}
\begin{proof}
For nonnegative integrable \(h\) of arbitrary mass,
\[
 I(P_\rho h)\le \min\{I(h),3\|h\|_1/(2\rho)\}.
\]
Place the derivative on either factor in the convolution and apply
Cauchy--Schwarz. The same inequality for a sum gives subadditivity
of \(I\). For \(R\ge2\) take \(0\le\zeta\le1\) equal to one on
\(m\le R\), zero on \(m\ge2R\), with \(|\nabla\zeta|\le C/R\).
Use the first bound for \(\zeta^2 f\) and the second for
\((1-\zeta^2)f\). Since \(W_\alpha G\ge m^{\alpha-\nu}I\), we get
\[
 I(P_\rho f)\le C R^{\nu-\alpha} I_{W_\alpha}
                  +C R^{-2}+C\rho^{-1}R^{-2}.
\]
Take \(R=2\rho^{-1/(2+\nu-\alpha)}\). By \eqref{wint} with upper
time \(\tau\), the integral of this bound over \([\tau/2,\tau]\)
is at most \(C_{\tau,f,\alpha}\rho^{\theta_\alpha-1}\) for
\(0<\rho\le1\). Lemma~\ref{debr}, Tonelli's theorem and \eqref{mon}
give, for \(\tau\le t<T_*\),
\[
 \GG_s(f(t))\le \frac2\tau\int_{\tau/2}^{\tau}\GG_s(f(u))\dd u
 \le C_{\tau,f,\alpha}s^{\theta_\alpha}.
\]

To recover the Sobolev bound, fix \(t\ge\tau\), \(t<T_*\), and set \(h=\sqrt{f(t)}\).
The integral of \(f(t,x-y)\log(f(t,x-y)/f_s(t,x))\) against
\(p_s(y)\dd y\dd x\) is exactly \(\GG_s(f(t))\).
Since \(a\log(a/b)-a+b\ge(\sqrt a-\sqrt b)^2\), the latter
dominates the squared error in approximating \(h(x-y)\) by
\(\sqrt{f_s(t,x)}\) in that measure. The best function of \(x\)
alone is \(P_s h(x)\). Hence by Plancherel with unitary Fourier
transform and phase \(e^{-ix\cdot\xi}\),
\[
 \int(1-e^{-2s|\xi|^2})|\widehat h(\xi)|^2\dd\xi
 =\|h\|_2^2-\|P_s h\|_2^2\le\GG_s(f(t)).
\]
Setting \(s=2^{-2j}\) bounds the squared \(L^2\) Fourier tail above
\(2^j\) by \(C2^{-2j\theta_\alpha}\) for \(j\ge0\). Summing annuli gives
the asserted \(H^\beta\) bound for \(\beta<\theta_\alpha\).
Now let \(\alpha\) approach two, choosing a fixed \(\alpha<2\)
for each \(\beta<2/\nu\). The constants need not remain bounded as \(\alpha\uparrow2\), so this
argument leaves the endpoint open.
In particular \(21/32<2/3\le2/\nu\), and the embedding
\(H^{21/32}(\R^3)\subset L^{32/9}(\R^3)\) gives the last assertion.
\end{proof}

\section{Local boundedness and classical regularity}\label{locsec}
We give the argument at the level of distributions to avoid assuming
an energy inequality for powers or truncations of \(f\) in advance.
Throughout the rest of the proof, \(A=A[f]\) and \(b=b[f]\).

\begin{prop}\label{local}
For every \(0<\tau<T<T_*\) and every finite \(R\),
\(f\) is bounded on \([\tau,T]\times B_R\).
\end{prop}
\begin{proof}
\emph{The equation for smooth tests.}
On \([\tau/2,T]\), Proposition~\ref{gain} and splitting at distance one
give \(\|U[f]\|_\infty+\|A\|_\infty\le C\) uniformly in time.
On the unit ball \(|\nabla K|+|b_0|\le C|z|^{-2}\). Outside, these
kernels belong to \(L^{48/11}\), since \((\nu-1)48/11>3\).
Apply Hardy--Littlewood--Sobolev to the first part, using
\(9/16-1/3=11/48\), and convolve the second part with \(L^1\). Then
Morrey's inequality gives
\begin{equation}\label{coef}
 \|\nabla A\|_{48/11}+\||b_0|*f\|_{48/11}\le C,\qquad
 |A(t,x)-A(t,y)|\le C |x-y|^{5/16}.
\end{equation}
In particular \(f(|b_0|*f)\) is bounded in \(L^1\) by interpolation
to \(f\in L^{48/37}\). We claim that
\begin{equation}\label{fp}
 \partial_t f=\partial_i\partial_j(A_{ij}f)-2\Div(bf)
\end{equation}
with summation over repeated indices.

For a compact smooth test \(\phi\), insert a smooth radial cutoff
vanishing on \(|v-w|<\epsilon\) and equal to one on
\(|v-w|>2\epsilon\) in the right side of \eqref{weak}, and cut off
both velocities at radius \(M\). Integrate by parts with
\(F(S_v-S_w)=(\nabla_v-\nabla_w)F\). The derivative of the radial
cutoff is killed by \(K(z)z=0\). Terms from the outer cutoffs are
bounded by \(CM^{-1}\int f U_\lambda[f]\). On removing the cutoffs
we obtain
\begin{align*}
 &-\tfrac12\iint F(S_v-S_w)^TK(v-w)(\nabla\phi_v-\nabla\phi_w)\\
 &=\tfrac12\iint F\{2b_0(v-w)\cdot(\nabla\phi_v-\nabla\phi_w)
                 +K(v-w):(D^2\phi_v+D^2\phi_w)\}\\
 &=\int f\,(A:D^2\phi+2b\cdot\nabla\phi).
\end{align*}
For the first line use Cauchy--Schwarz with the dissipation and
\(C\iint F |v-w|^{4-\nu}\). In the second, the gradient difference
gives the integrable majorant \(CF|v-w|^{2-\nu}\). The split into
individual drift terms in the last line uses the stronger \(L^1\)
bound just proved. These estimates hold after time integration,
proving \eqref{fp}.

\smallskip\noindent\emph{A local increase in integrability.}
Suppose we have a uniform \(L^q\) estimate on a ball for times in
\([a,T]\), with \(q\ge16/9\). On a strictly smaller ball for times
in \([a+h,T]\), \(h>0\), we claim a uniform \(L^p\) estimate whenever
\begin{equation}\label{boot}
 q<p\le\infty,\qquad \Delta_q=1/q-1/p<5/48 .
\end{equation}
For a target point \((t,x)\) there, use the backward heat kernel
\(\Gamma(u,y)\) centered at \(x\) with covariance
\(2\varepsilon I+2\int_u^t A(l,x)\dd l\), \(t-h\le u\le t\),
\(0<\varepsilon<1\). It solves
\(\partial_u\Gamma+A(u,x):D_y^2\Gamma=0\). Testing \eqref{fp}
gives
\begin{align*}
 P_\varepsilon f(t,x)
 &=\int \Gamma(t-h,y) f(t-h,y)\dd y\\
 &\quad +\int_{t-h}^t\!\!\int
 \big[(A(u,y)-A(u,x)):D_y^2\Gamma+2b(u,y)\cdot\nabla_y\Gamma\big]
 f(u,y)\dd y\dd u .
\end{align*}
Here is the justification. For fixed \(\varepsilon>0\) multiply
\(\Gamma\) by a smooth cutoff at radius \(M\). On its support
\(\Gamma\) is absolutely continuous in time with values in \(C^2\)
because the covariance is Lipschitz and bounded below by
\(2\varepsilon I\). Time mollification, after constant extension at
both ends, converges in \(W^{1,1}_t C^2_y\) there. The time derivative term passes using the mass bound, the second
derivatives using \(\|A\|_\infty\), and the first derivatives using
\(\sup_u\|bf\|_1<\infty\). This justifies the compact test in
\eqref{fp}, including both endpoints by narrow continuity. The terms differentiating the cutoff are bounded at each
time by \(C_{\varepsilon,h} M^{-1}(\|f\|_1+\|bf\|_1)\), since
\(A,\Gamma,\nabla\Gamma\) are bounded. The remaining terms pass by
dominated convergence as \(M\to\infty\).

With \(\rho=t-u+\varepsilon\), \eqref{ell} on the target ball
and the global upper bound on \(A\) give
\[
 2c_R\rho I\le 2\varepsilon I+2\int_u^t A(l,x)\dd l
       \le 2C\rho I .
\]
The lower constant depends on the ball, which is why the argument
is local. Differentiating the Gaussian in \(y\), using \eqref{coef}
and absorbing \(|x-y|^{5/16}\) into a wider Gaussian bounds the two
kernels multiplying \(f\) and \(bf\), respectively, by
\[
 C\rho^{-1+5/32}p_{C'\rho}(x-y),\qquad
 C\rho^{-1/2}p_{C'\rho}(x-y).
\]
The first term of the representation is bounded by mass and \(h\).
Contributions from outside the original ball are bounded by separation,
mass and the global \(L^1\) estimate on \(bf\). Inside the ball use
Young's convolution inequality with \(f\in L^q\) and
\(bf\in L^k\), \(1/k=1/q+11/48<1\).
The two \(L^p\) bounds on the integrands in time are, respectively,
\[
 C\rho^{-1+5/32-3\Delta_q/2},\qquad
 C\rho^{-1/2-3(\Delta_q+11/48)/2}.
\]
Both powers are \(-27/32-3\Delta_q/2>-1\) by \eqref{boot}, so
the time integrals are bounded uniformly in \(\varepsilon\).
At each fixed \(t\), \(P_\varepsilon f(t)\to f(t)\) at spatial
Lebesgue points. Fatou's lemma for finite \(p\), or the pointwise
bound for \(p=\infty\), proves the claim. Decrease the
reciprocal exponent from \(9/16\) to zero in six steps of \(3/32\),
using nested balls between \(B_{R+1}\) and \(B_R\) and subdividing the
time margin \(\tau/2\). This proves local boundedness.
\end{proof}

In particular \(\nabla f=2\sqrt f\,\nabla\sqrt f\) belongs to
\(L^2_{\rm loc}\) in time and velocity by \eqref{base}.
The drift \(b\) is locally bounded by splitting the convolution at
distance one. The divergence equation \eqref{eq:land} follows from
\eqref{fp} by the product rule. Its flux is locally in \(L^2\), so
\(\partial_t f\) is locally in \(L^2_t H^{-1}_v\).

\subsection{Velocity derivatives and the first two time derivatives}
We give the local argument directly. In particular, we need no
suitability assumption in addition to the weak formulation. We use the
standard interior De Giorgi estimate with bounded divergence data and
the interior divergence-form Schauder estimate \cite{Lieberman}.
In this proof \(C^\sigma\), \(0<\sigma<1\), denotes H\"older continuity
in the metric \(|x-y|+|t-u|^{1/2}\).

\begin{proof}[Proof of Theorem~\ref{A}]
The Sobolev bound is Proposition~\ref{gain}. On any relatively compact
positive-time cylinder the equation is uniformly parabolic with
bounded diffusion and bounded divergence data \(-fb\). Its local
energy solution therefore belongs to \(C^\sigma\) on smaller cylinders
for some \(\sigma>0\). The continuous version agrees at every time
with the distributional representative.

For any of \(K,b_0,c_\lambda\), split the convolution kernel with a
smooth cutoff in \(z\) supported near zero. The near kernel is a finite
measure. Choose the support so small that its convolution uses only a
slightly larger cylinder. It preserves local \(C^\sigma\) bounds and
commutes with velocity differentiation of the density there. For the
far kernel \(J\), every spatial derivative is smooth and bounded, as
are its next two derivatives. For \(\phi_x(w)=\partial_x^\ell J(x-w)\)
equation \eqref{fp} gives
\begin{equation}\label{taildiff}
 \partial_t\int f(t,w)\phi_x(w)\dd w
 =\int f(t,w)\big[A(t,w):D_w^2\phi_x(w)
                     +2b(t,w)\cdot\nabla_w\phi_x(w)\big]\dd w .
\end{equation}
Cutoffs can be removed by the uniform bounds on \(A\), mass and
\(\|bf\|_1\). In particular every spatial derivative of the far part
is locally Lipschitz in time. This proves local \(C^\sigma\) bounds
for \(A,b,c[f]\).

Divergence-form Schauder estimates now give
\(\nabla f\in C^\sigma_{\rm loc}\), decreasing \(\sigma\) if necessary.
Inductively suppose all spatial derivatives through order \(j\ge1\)
are locally \(C^\sigma\). The same holds for the three coefficients
by the split above. For \(|\ell|=j\), the equation for
\(\partial_v^\ell f\) has leading flux \(A\nabla\partial_v^\ell f\)
and remaining flux
\[
 -\partial_v^\ell(fb)+
 \sum_{0<i\le\ell}\binom{\ell}{i}
       (\partial_v^i A)\nabla\partial_v^{\ell-i} f ,
\]
which is locally \(C^\sigma\). To justify its energy regularity, take
a first spatial difference quotient of the equation at order \(j-1\).
The quotient of the lower flux is locally bounded by the induction
hypothesis, as is the quotient of \(A\) times the old gradient. The
quotient of the unknown is bounded as well. Testing with that quotient
times a squared interior cutoff bounds its gradient in local \(L^2\)
uniformly in the increment, by ellipticity and Young's inequality.
Passing weakly gives the required energy derivative. Schauder's
estimate thus gives order \(j+1\). All these arguments are interior.

The product rule and \(\Div A=b\) give
\begin{equation}\label{nondiv}
 \partial_t f=A:D_v^2 f+c[f]f .
\end{equation}
The right side and every spatial derivative are continuous. Hence the
identity is classical with all these derivatives. To differentiate once
more, the near convolutions can now be differentiated in time directly.
For the far convolutions, the right side of \eqref{taildiff} is
continuous. Indeed on bounded \(w\)-sets use local continuity and on
the complement use the uniform smallness of \(\int f\) and
\(\int |bf|\) there. The latter follows from \eqref{coef} and
interpolation of the \(L^1\) tail with the uniform \(L^{16/9}\) bound
to \(L^{48/37}\). Thus \(A,c[f]\) and all their spatial derivatives
have one continuous time derivative. Differentiating \eqref{nondiv}
proves the claim.
\end{proof}

Repeating \eqref{taildiff} would require estimates for derivatives
at unbounded \(w\). We return to this issue in Section~\ref{timesec}
after proving a uniform bound for \(f\).

\section{Truncations on an expanding exterior region}\label{truncsec}
Fix \(0<\tau<T<T_*\) and work on \([a,T]\), \(a=\tau/4\).
Hereafter in the exterior argument set \(W=W_{3/2}=m^{3/2}\).
All finite constants in what follows may depend on this interval and
on the solution. We adapt the exterior argument of \cite[Sections
6--8]{Xu}. The difficulty in passing to the full class here is that
the drift estimate available from \eqref{wint} is only integrable in time.
A large derivative of a fixed cutoff in the drift term would then
produce a Gronwall factor growing too rapidly with the iteration index.
We move the cutoff to remove that derivative.

\subsection{A time-integrable radial drift bound}
The transverse eigenvalue of \(WG\) is \(m^{1/2+\lambda}\).
It is useful even for bounding the \emph{radial} part of the drift.

\begin{lemma}\label{drift}
There is a nonnegative \(\mathfrak b\in L^1([a,T])\) such that
\[
 |b(t,v)\cdot\widehat v|\le |v| \mathfrak b(t),\qquad |v|\ge 4,
\]
for almost every \(t\).
\end{lemma}
\begin{proof}
Write \(M=m(v)\), \(z=v-w=l\widehat v+y\), \(y\perp v\), and
\(\Pi^\perp_v=I-\widehat v\otimes\widehat v\). For
\(|v-w|\le2\), the directions of \(v,w\) differ by at most \(C/M\),
so
\[
 \int_{B_2(v)} f_w|\Pi^\perp_v S_w|^2\dd w
 \le C M^{-1/2} I_W(t).
\]
Indeed \(WG\) has eigenvalues \(m^{-3/2+\lambda}\) and \(m^{1/2+\lambda}\) in
the radial and transverse directions. The squared projection error
costs at most \(C M^{-2}|S_w|^2\), which is controlled by
\(C M^{-1/2}|S_w|_{WG(w)}^2\) on this ball. Here \(WG(w)\)
denotes \(W(w)G(w)\). By Hardy's inequality on a
cutoff of \(\sqrt f\) supported on \(B_2(v)\),
\[
 \int_{B_1(v)}\frac{f_w}{|v-w|^2}\dd w\le
 C(1+M^{3/2} I_W(t)).
\]

To use the transverse derivative bound for the radial component of
\(b\), we express the absolute radial kernel as a divergence in the
two transverse variables in the Coulomb case. Set
\[
 \mathbf Z(l,y)=\frac{y}{|y|^2}\left(1-\frac{|l|}{\sqrt{l^2+|y|^2}}\right).
\]
Then \(|\mathbf Z|\le |z|^{-1}\) and
\(\Div_y \mathbf Z=|l|/|z|^3\) in distributions on \(\R^3\).
For each \(l\ne0\) this follows by differentiation, and both sides
are locally integrable in \((l,y)\), so Fubini gives the identity.
On \(B_1\), \(4\pi|b_0(z)\cdot\widehat v|=|l||z|^{-\nu}
\le |l|/|z|^3\). Integrate the divergence
against \(f(v-z)\) times a cutoff equal to one on \(B_{1/2}\)
and supported on \(B_1\). To justify this step, mollify the cutoff times \(f(v-\cdot)\).
The approximants converge in \(H^1\) and almost everywhere with a
common bound on a fixed larger ball. Use \(\mathbf Z\in L^2_{\rm loc}\) for
the gradient pairing and \(\Div_y \mathbf Z\in L^1_{\rm loc}\) for dominated
convergence on the other side. The cutoff derivative
costs a bounded amount. Cauchy--Schwarz bounds the rest by
\[
 C(1+M^{3/2} I_W)^{1/2}(M^{-1/2}I_W)^{1/2}
 \le C M^{1/2}(1+I_W).
\]
Away from \(B_{1/2}\) the kernel is bounded. We can therefore take \(\mathfrak b=C(1+I_W)\) by
Proposition~\ref{wfi}.
\end{proof}

\subsection{Truncated entropy}
We record the chain rule for the time-dependent weights used below.
For our particular truncation it suffices to treat a piecewise smooth
derivative with one possible corner.

\begin{lemma}\label{chain}
On a bounded time interval \(J\), suppose \(u\) is locally bounded
in space uniformly in time, with \(u\in L^2(J;H^1_{\rm loc})\) and
\(\partial_t u\in L^2(J;H^{-1}_{\rm loc})\). Let \(q\) be absolutely
continuous in time with values in \(C^1\), with integrable derivative
and a fixed compact spatial support. Let \(\Psi\) have Lipschitz
derivative and be \(C^2\) off finitely many levels.
For the locally \(L^2\)-continuous representative,
\[
 \frac{d}{dt}\int q\Psi(u)
 =\langle\partial_tu,q\Psi'(u)\rangle+\int(\partial_tq)\Psi(u)
\]
in the absolutely continuous sense.
\end{lemma}
\begin{proof}
Localize to a larger ball with a cutoff. The energy-space time
continuity theorem \cite[Chapter III]{LM} gives the stated
representative. On interior time intervals take time mollifications
\(u_j\). They converge in local \(L^2_t H^1_v\), their derivatives
in local \(L^2_t H^{-1}_v\), and along a subsequence \(u_j\to u\)
almost everywhere with a common local bound. In the gradient of
\(\Psi'(u_j)\) the term with \(\nabla(u_j-u)\) tends to zero in
\(L^2\) by the Lipschitz bound. For the remaining term use dominated
convergence against \(|\nabla u|^2\), since \(\nabla u=0\) almost
everywhere on each exceptional level. Hence \(q\Psi'(u_j)\) converges
strongly in \(L^2_t H^1_0\). The term with \(\partial_tq\) passes
by domination by \(C\|\partial_t q(t)\|_\infty\). The classical
formula for the mollifications gives the assertion in distributions.
Its right side is integrable on \(J\), and local \(L^2\) continuity
identifies the endpoints.
\end{proof}

For \(k\ge k_0\) introduce the functions of \(f\)
\[
 F_k=f\one_{\{f>k\}},\quad g_k=(f-k)_+,\quad
 h_k=(\sqrt f-\sqrt k)_+^2,\quad
 \psi_k=(f\log(f/k)-f+k)\one_{\{f>k\}} .
\]
For a nonnegative weight \(p\) let
\begin{align*}
 E_{p,k}&=\int p^2\psi_k,\qquad
 L_{p,k}=\int p^2 F_k |S|^2_{A[f\one_{\{f\le k\}}]},\\
 D_{p,k}&=\tfrac12\iint F_k(v)F_k(w)
       |p_v S_v-p_w S_w|^2_{K(v-w)},\qquad
 B_{p,k}=D_{p,k}+L_{p,k}.
\end{align*}
Let \(p\) be smooth in velocity with fixed compact support and
absolutely continuous in time with integrable local \(C^2\) derivative
bounds. We extend Xu's identity \cite[Lemma 8.1]{Xu} to these weights
and to the nonlocal reaction for \(\lambda>0\). Define
\begin{align*}
 \mathcal C_p(g)&=\iint g_v g_w \big[
  (\nabla p_v)^T K(v-w)\nabla p_w\\[-2pt]
 &\hspace{39mm}{}+b_0(v-w)\cdot(p_v\nabla p_w-p_w\nabla p_v)\big]\dd v\dd w .
\end{align*}
Here \(\nabla p_w\) denotes the gradient evaluated at \(w\).

\begin{prop}\label{truncprop}
At every \(k\ge k_0\) the following identity holds in the absolutely continuous sense.
\begin{equation}\label{trunc}
 \frac{d}{dt}E_{p,k}+B_{p,k}
 =\mathcal R_{p,k}+\int\psi_k(\partial_t+A:D^2+2b\cdot\nabla)p^2
    -\mathcal C_p(g_k),
\end{equation}
where
\begin{align}
 \mathcal R_{p,k}
 &=\int p^2 g_k\big(c_\lambda*\min(f,k)\big)\nonumber\\
 &\quad+\tfrac12\iint(p_v-p_w)^2g_k(v)g_k(w)c_\lambda(v-w)\dd v\dd w .
 \label{react}
\end{align}
At \(\lambda=0\) the last integral uses the diagonal measure and is
zero, so \(\mathcal R_{p,k}=k\int p^2g_k\).
\end{prop}

\begin{proof}
\emph{Chain rule and drift.}
Use Lemma~\ref{chain} with \(q=p^2\) and
\(\Psi'(x)=\log_+(x/k)\) for \(x>0\), extended by zero below \(k\).
The energy hypotheses follow from Section~\ref{locsec}.
Testing the flux with \(p^2\Psi'(f)\) gives the diffusion integral
\(-\int p^2 F_k |S|_A^2\) and the term
\[
 -\int \nabla p^2\cdot A\nabla\psi_k
 =\int\psi_k(A:D^2+b\cdot\nabla)p^2 .
\]
In the drift use \(\nabla g_k=F_k S\), \(f\Psi'(f)=\psi_k+g_k\).
The two terms containing \(g_k\) give
\[
 \int p^2 b\cdot\nabla g_k+\int g_k b\cdot\nabla p^2
 =\int p^2 c[f]g_k .
\]
The remaining term gives the second copy of \(\int\psi_k b\cdot\nabla p^2\).
Together these equalities yield
\[
 \frac{d}{dt}E_{p,k}+\int p^2 F_k |S|_A^2
 =\int p^2 c[f]g_k+\int\psi_k(\partial_t+A:D^2+2b\cdot\nabla)p^2 .
\]

\smallskip\noindent\emph{The pair cross term.}
Expanding \(D_{p,k}\) shows that the diffusion integral on the left
equals \(B_{p,k}+\iint p_v p_w\nabla g_k(v)^T K(v-w)\nabla g_k(w)\).
The weight \(p_vp_w\) restricts the cross term to a compact set in
both variables. For this term the distributional product rule gives
\begin{align*}
 \partial_{v_i}\partial_{w_j}[p_vp_w K_{ij}(v-w)]
 &=(\nabla p_v)^T K(v-w)\nabla p_w\\
 &\quad+b_0(v-w)\cdot(p_v\nabla p_w-p_w\nabla p_v)
       +p_v p_w c_\lambda(v-w).
\end{align*}
Thus double integration by parts makes the cross term equal to
\(\mathcal C_p(g_k)+\iint p_vp_w g_k(v)g_k(w)c_\lambda(v-w)\dd v\dd w\).
One may first multiply \(g_k\) by a cutoff equal to one on a
neighborhood of the support of \(p\) and mollify in space.
The left bilinear form passes by \(H^1\) convergence, since the
restriction of \(K\) to the difference ball is in \(L^1\).
On the right use
\begin{equation}\label{pcancel}
 p_v\nabla p_w-p_w\nabla p_v
 =p_v(\nabla p_w-\nabla p_v)+(p_v-p_w)\nabla p_v .
\end{equation}
The two terms in the bracket of \(\mathcal C_p\) are consequently
bounded on compact sets by \(C_p |v-w|^{2-\nu}\).
This is locally integrable, and \(c_\lambda\) has finite mass on the
difference ball. Young's inequality gives continuity in \(L^2\) of
both density factors, including the diagonal case.

\smallskip\noindent\emph{Cancellation of the quadratic reaction.}
At \(\lambda=0\) the cross term subtracts \(\int p^2g_k^2\) from
\(\int p^2fg_k\), leaving exactly \(k\int p^2g_k\). In general split
\(f=g_k+\min(f,k)\). In the part with two factors of \(g_k\),
interchange \(v,w\) and average the two expressions. The weight becomes
\((p_v^2+p_w^2)/2-p_vp_w=(p_v-p_w)^2/2\). This proves \eqref{react}
and \eqref{trunc}.
\end{proof}

\subsection{Moving weights}
Let \(P=\sqrt W\), choose \(R\ge4\), and set
\[
 L(t)=R\exp\left(2\int_a^t \mathfrak b(u)\dd u\right),\quad
 l_n=2-2^{-n},\quad k_n=k_0l_n,\quad
 \Omega_n(t)=\{|v|>l_n L(t)\},\quad n\ge0 .
\]
Take a nondecreasing smooth \(\chi_n\in[0,1]\) vanishing up to
\(l_n\), equal to one from \(l_{n+1}\) on, with
\(|\chi_n^{(j)}|\le C 2^{jn}\) for \(j=1,2\).
Set \(p_n=P\chi_n(|v|/L(t))\), \(E_n=E_{p_n,k_n}\),
\(B_n=B_{p_n,k_n}\). In estimates \(C \Lambda^n\) denotes a geometric
bound with constants independent of \(R,n\). The base \(\Lambda>1\)
may be enlarged a finite number of times.

The choice of \(L\) gives the following sign on the transition annulus.
\[
 (\partial_t+2b\cdot\nabla)(|v|/L)
 =\frac{2}{L}(b\cdot\widehat v-\mathfrak b|v|)\le0.
\]
Thus \((\partial_t+2b\cdot\nabla)p_n^2\le C \mathfrak b p_n^2\),
with \(C\) independent of \(n\). Spatial derivatives satisfy
\[
 |\nabla p_n|\le C2^n m^{-1/4},\qquad
 |D^2p_n|\le C4^n m^{-5/4},\qquad
 |D^2(p_n^2)|\le C4^n m^{-1/2},
\]
and vanish off \(\Omega_n\). For \(0\le g\le f\),
\begin{equation}\label{cerror}
 |\mathcal C_{p_n}(g)|\le C \Lambda^n\int_{\Omega_n}Wg .
\end{equation}
Indeed the bracket is supported on \(\Omega_n\times\Omega_n\).
For \(|v-w|\le1\), \(m\) is comparable along the segment.
Use \eqref{pcancel} with the displayed bounds on the gradient and
Hessian. The factor \(|v-w|\) cancels one power of the singularity
of \(b_0\). Together these estimates
give an upper bound \(C \Lambda^n/|v-w|\), and \(U[f]\) is bounded.
For \(|v-w|>1\) the bracket is bounded by
\(C \Lambda^n(W_v+W_w)\), which suffices by mass.

For the reaction, \(c_\lambda*\min(f,k)\le k+C\), since
\(c_\lambda\) has mass one in the unit ball and is bounded outside.
For \(0<\lambda<1\), on \(|v-w|\le1\) the second kernel in
\eqref{react}, including the squared weight difference, is at most
\(C \Lambda^n |v-w|^{2-\nu}\). At least one velocity belongs to
\(\Omega_n\) where the difference is nonzero. Symmetry and boundedness
of \(U_\lambda[f]\) give the bound \(C \Lambda^n\int_{\Omega_n} Wg_k\)
on this part. Outside use \((p_v-p_w)^2\le2p_v^2+2p_w^2\) and mass.
For \(k=k_n\le2k_0\) we conclude that
\(\mathcal R_{p_n,k_n}\le C \Lambda^n\int_{\Omega_n} W F_{k_n}\).

The tails needed for removing large-velocity cutoffs are uniform.
Proposition~\ref{gain} and mass bound \(f\) in \(L^{8/5}\) by
interpolation. H\"older's inequality gives
\[
 \int m^{5/3} f^{11/10}
 \le \left(\int m^2 f\right)^{5/6}
      \left(\int f^{8/5}\right)^{1/6}.
\]
Since \(\psi_k+F_k\le C f^{11/10}\) for \(k\ge k_0\),
\begin{equation}\label{small}
 \sup_{a\le t\le T}\int_{|v|>R} W(\psi_k+F_k)
 \le C R^{-1/6}.
\end{equation}
In \eqref{trunc} use \(p_n\) times an outer cutoff equal to one
inside radius \(M\) and zero beyond \(2M\), with derivatives of
orders \(j=1,2\) bounded by \(CM^{-j}\). Take this cutoff radial. The spatial derivative
estimates, \eqref{cerror} and the reaction bound remain uniform in
\(M\). Only \(b\cdot\widehat v\) occurs when the drift differentiates
this cutoff.
The extra drift term integrated in time is bounded by
\(C\|\mathfrak b\|_1 M^{-1/6}\) by Lemma~\ref{drift} and \eqref{small}.
The diffusion terms from differentiating the outer cutoff have
absolute integrals bounded by \(C 4^n M^{-2}\int_a^T\int W\psi_{k_n}\),
by boundedness of \(A\). For fixed \(n\) these vanish. The entropy
at each endpoint converges by \eqref{small}. Fatou's lemma on the
nonnegative dissipations then gives, for
\(a\le u\le t\le T\),
\begin{align}
 E_n(t)+\int_u^t B_n
 &\le E_n(u)+C\int_u^t \mathfrak b(s)E_n(s)\dd s
       +C \Lambda^n\int_u^t Q_n(s)\dd s,\label{gr}\\
 Q_n(s)&=\int_{\Omega_n(s)} W(\psi_{k_n}+F_{k_n}) .
 \nonumber
\end{align}
In particular, by Gronwall and substitution of the resulting bound
back into \eqref{gr},
\begin{equation}\label{en}
 \sup_{u\le t\le T} E_n(t)+\int_u^T B_n
 \le C\left(E_n(u)+\Lambda^n\int_u^T Q_n\right).
\end{equation}

\section{Closing the exterior estimate}\label{nashsec}
To close \eqref{en}, we need to control \(Q_n\) by the entropy
and dissipation at earlier levels. The weighted gradient estimate
is weakest along the radial direction. The pair dissipation controls
that missing derivative on each small cell. We prove the functional
estimate for the weakly differentiable truncations used here.

\subsection{A mixed Nash inequality}
We use Xu's transverse and longitudinal estimates
\cite[Section 6 and Proposition 7.1]{Xu}. We give the proof for weakly
differentiable compactly supported data and track the dependence on
the kernel exponent. Write
\[
 u_\lambda=\tfrac12-\tfrac{\lambda}{6},\qquad
 v_\lambda=\tfrac12+\tfrac{\lambda}{6}.
\]

\begin{lemma}\label{nash}
Let \(0\le h\le g\le \varphi\) be compactly supported integrable functions,
\(g^2\le C_0 \varphi h\), \(\sqrt h\in H^1\), and \(\nabla g=\varphi\sigma\)
weakly, with \(\int \varphi|\sigma|^2<\infty\).
In coordinates with first axis distinguished, set
\begin{align*}
 \mu&=\int \varphi,\quad
 Y=\int \varphi(\sigma_2^2+\sigma_3^2)
       +4\int|\nabla\sqrt h-\tfrac12\sqrt \varphi\sigma|^2,\\
 D&=\tfrac12\iint \varphi_v \varphi_w|\sigma_v-\sigma_w|_{K(v-w)}^2.
\end{align*}
Then
\begin{equation}\label{mixed}
 \int h^{5/3}\le C\big(\mu^{2/3}Y+\mu^{u_\lambda}Y^{v_\lambda}D^{1/3}\big),
\end{equation}
where \(C\) depends only on \(C_0,\nu\).
\end{lemma}
\begin{proof}
We first recover a bound for the derivative in the distinguished
direction on a cell of diameter at most \(\ell\). Assume the support
is contained in that cell and write
\(\mu_g=\int g>0\), \(I_i=\int \varphi\sigma_i^2\), \(X_0=I_2+I_3\).
Denote the centers of mass of \(\varphi,g\) by \(\bar v,\bar v_g\) and
let \(\Sigma_{ij}=\int \varphi(v)(v_i-\bar v_i)(v_j-\bar v_j)\dd v\).
For \(j=2\) or \(3\), multiply
\[
 (v_1-w_1)(\sigma_j(v)-\sigma_j(w))-
 (v_j-w_j)(\sigma_1(v)-\sigma_1(w))
\]
by \(\varphi_w(w_j-\bar v_j)\) and integrate in \(w\).
Integration by parts using \(\nabla g=\varphi\sigma\) gives
\(\Sigma_{jj}\sigma_1(v)-\Sigma_{1j}\sigma_j(v)+\mu_g(v_1-\bar v_{g,1})\).
Its squared \(L^2(\varphi\dd v)\) norm is at most \(C \ell^\nu \Sigma_{jj}D\)
by Cauchy--Schwarz and the cross product formula for \(K\).
Moreover \(\Sigma_{jj} I_j\ge \mu_g^2\) by testing \(\partial_j g\)
against \(v_j-\bar v_j\), and \(\Sigma_{1j}^2\le \ell^2\mu \Sigma_{jj}\).
Dividing the squared norm estimate by \(\Sigma_{jj}^2\) gives
\[
 I_1\le C\left(\frac{\ell^\nu D}{\Sigma_{jj}}+
       \frac{\ell^2\mu I_j}{\Sigma_{jj}}+
       \frac{\mu_g^2 \ell^2\mu}{\Sigma_{jj}^2}\right).
\]
Inserting \(1/\Sigma_{jj}\le I_j/\mu_g^2\) gives
\begin{equation}\label{long}
 I_1\le C \mu_g^{-2}(\ell^\nu X_0 D+\ell^2\mu X_0^2).
\end{equation}

Set \(\mathcal Y=Y+\mu/\ell^2\) and \(E_i=\int|\partial_i\sqrt h|^2\).
For each \(i\), \(E_i\le (I_i+Y)/2\) by the gradient defect in
\(Y\). In particular \(E_2+E_3\le C Y\).
Applying the Sobolev inequality to \(\sqrt h\) after a diagonal change
of variables with determinant one gives
\(\|\sqrt h\|_6^2\le C(E_1E_2E_3)^{1/3}\). Indeed choose the three
scales so that the rescaled energies are equal. If an energy is zero,
compact support gives \(h=0\). Interpolating with \(L^2\) now yields
\[
 \int h^{5/3}\le C\left(\int h\right)^{2/3}
 \left(\prod_{i=1}^3\int|\partial_i\sqrt h|^2\right)^{1/3}
 \le C \mu_g^{2/3}(I_1+Y)^{1/3} \mathcal Y^{2/3}.
\]
Use \eqref{long} for \(I_1\). The factor \(\mu_g^{2/3}\)
cancels \(\mu_g^{-2/3}\) from its cube root. The term involving
only \(Y\) costs at most \(C\mu^{2/3}\mathcal Y\), which is bounded by
\(C\ell^{2/3}\mu^{1/3}\mathcal Y^{4/3}\) since \(\mu\le\ell^2 \mathcal Y\). Thus
\begin{equation}\label{cell}
 \int h^{5/3}\le C(\ell^{\nu/3} \mathcal Y D^{1/3}+\ell^{2/3}\mu^{1/3}\mathcal Y^{4/3}).
\end{equation}
This also holds if \(\mu_g=0\), since then \(h=0\).

For arbitrary support take a nonnegative smooth quadratic partition
\(\sum_j\zeta_j^2=1\) on cubes of diameter \(C\ell\), of bounded overlap
with \(\sum_j|\nabla\zeta_j|^2\le C/\ell^2\), obtained by rescaling
translates of a fixed bump and normalizing. On each cell multiply
\(\varphi,g,h\) by \(\zeta_j^2\), and use
\[
 \sigma^{(j)}=\sigma+2(g/\varphi)\nabla\log\zeta_j
\]
where \(\zeta_j\varphi>0\), and zero elsewhere. All quotients
involving a vanishing density are taken to be zero.
Then \(\nabla g_j=\varphi_j\sigma^{(j)}\) and the new gradient defect is
\[
 \zeta_j(\nabla\sqrt h-\tfrac12\sqrt \varphi\,\sigma)
       +(\sqrt h-g/\sqrt \varphi)\nabla\zeta_j .
\]
Write \(\mu_j,Y_j,D_j\) for the localized quantities and
\(\mathcal Y_j=Y_j+\mu_j/\ell^2\). Since \(g^2/\varphi\le C_0h\), summing gives
\begin{equation}\label{cut}
 \sum_j \mathcal Y_j\le C(Y+\mu/\ell^2),\qquad
 \sum_jD_j\le C D+C \ell^{-2}\int h U_\lambda[\varphi].
\end{equation}
Here the bound for \(\mathcal Y_j\) follows by summing the two squared terms
in the gradient defect together with the transverse contributions
of \(\sigma^{(j)}\). For the second inequality, expand the difference of the two localized
scores. The error at \(v\) is bounded after summation by integrating
\(C \varphi_w(g_v^2/\varphi_v)|v-w|^{2-\nu}\sum_j\zeta_j(w)^2|\nabla\zeta_j(v)|^2\).
The error at \(w\) gives the same bound.

To estimate the potential, let \(\bar h(y)=\int h(l,y)\dd l\) on the
transverse plane. Cauchy--Schwarz gives
\(\int|\nabla\sqrt{\bar h}|^2\le\int|\nabla_\perp\sqrt h|^2\le C Y\).
For the first inequality, apply Cauchy--Schwarz to
\(\nabla\bar h=2\int\sqrt h\,\nabla_\perp\sqrt h\dd l\) and
regularize the square root at zero. In two dimensions,
\(\|u\|_6\le C\|u\|_2^{1/3}\|\nabla u\|_2^{2/3}\) applied to
\(u=\sqrt{\bar h}\) gives
\(\|\bar h\|_3\le C\mu^{1/3}Y^{2/3}\).
If \(Y=0\), \(h=0\). Otherwise \(\|U[h]\|_\infty\le
\||\cdot|^{-1}*\bar h\|_{L^\infty(\R^2)}\) since distance decreases
under projection. Split the convolution of \(\bar h\)
with \(|y|^{-1}\) at \((\mu/Y)^{1/2}\), using this \(L^3\) bound
inside and mass outside. For splitting radius \(r\) the two bounds
are \(C r^{1/3}\mu^{1/3}Y^{2/3}\) and \(\mu/r\). This gives \(\|U[h]\|_\infty\le C\sqrt{\mu Y}\),
and H\"older's inequality yields
\[
 \|U_\lambda[h]\|_\infty\le\mu^\lambda\|U[h]\|_\infty^{1-\lambda}
 \le C\mu^{(1+\lambda)/2}Y^{(1-\lambda)/2}.
\]
Consequently \(\int hU_\lambda[\varphi]=\int \varphi U_\lambda[h]\le
\mu\|U_\lambda[h]\|_\infty\). Apply \eqref{cell} on each cell, sum
using bounded overlap and use
\(\sum_j \mathcal Y_jD_j^{1/3}\le(\sum_j\mathcal Y_j)(\sum_jD_j)^{1/3}\) and
\(\sum_j\mu_j^{1/3}\mathcal Y_j^{4/3}\le\mu^{1/3}(\sum_j\mathcal Y_j)^{4/3}\).
The sum of the cell integrals controls \(\int h^{5/3}\), since the quadratic
partition and bounded overlap give \(\sum_j\zeta_j^{10/3}\ge c>0\).
At \(\ell=(\mu/Y)^{1/2}\), \eqref{cut} gives
\[
 \sum_j \mathcal Y_j\le CY,\qquad
 \sum_j D_j\le C\big(D+\mu^{(1+\lambda)/2}Y^{(3-\lambda)/2}\big).
\]
In the first term of \eqref{cell},
\(\ell^{\nu/3}Y=\mu^{u_\lambda}Y^{v_\lambda}\).
Multiplying by the cube root of the error gives \(C\mu^{2/3}Y\),
as does the second term of \eqref{cell}. This proves \eqref{mixed}.
\end{proof}

\subsection{Localization of the inequality}
We adapt \cite[Proposition 7.2]{Xu}. The choice of weight will be
visible before any summation over cells.
Fix a time when the preceding spatial estimates hold and a threshold
\(k\ge k_0\). Suppose every point within distance \(c_*\delta\) of a
set \(U\) belongs to an open set \(V\), where \(0<\delta\le1\) and
\(c_*\) is a sufficiently large universal constant. Suppose \(p=P\)
on \(V\). Set
\[
 M=\int_V W F_k,\qquad Z=\int_V W F_k |S|_G^2,\qquad
 B'=Z+D_{p,k}.
\]
Then
\begin{equation}\label{weightednash}
 \int_U W h_k^{5/3}\le C\delta^{-2}
 \left[M^{2/3}(B'+M)+M^{u_\lambda}(B'+M)^{v_\lambda+1/3}\right].
\end{equation}

To verify this, take the quadratic partition from Lemma~\ref{nash}
at scale \(\delta\) and keep cells meeting \(U\). They lie inside \(V\).
Use \((\varphi,g,h,\sigma)=(F_k,g_k,h_k,S)\) in the cell construction of Lemma~\ref{nash}. We have
\(g_k^2\le4F_k h_k\), \(\nabla g_k=F_k S\), and
\(2\nabla\sqrt{h_k}=\sqrt{F_k}S\) almost everywhere.
Local \(H^1\) regularity of \(\sqrt f\) verifies the finiteness required
on each cell. Write \(R_j=m(v_j)\), where \(v_j\) is its center,
and \(W_j=R_j^{3/2}\). Choose the longitudinal axis parallel to
\(v_j\) when \(|v_j|\ge4\), and arbitrary otherwise. On the cell,
\[
 R_j^{-1+\lambda}|\Pi^\perp_j S|^2\le C |S|_{G(v)}^2
\]
for the transverse projection \(\Pi^\perp_j\), since the angle error
is \(O(R_j^{-1})\) at large velocities.
For the data on each retained cell, denote the quantities of
Lemma~\ref{nash} by \(\mu_j,Y_j,D_j\) and set
\[
 M_j=W_j\mu_j,\qquad Z_j=W_jR_j^{-1+\lambda}Y_j,\qquad E'_j=W_jD_j.
\]
The two terms in \eqref{mixed} become
\begin{align}
 W_j\mu_j^{2/3}Y_j
 &=M_j^{2/3}Z_j\, R_j^{1-\lambda}W_j^{-2/3},\label{convert}\\
 W_j\mu_j^{u_\lambda}Y_j^{v_\lambda}D_j^{1/3}
 &=M_j^{u_\lambda}Z_j^{v_\lambda}(E'_j)^{1/3}
     R_j^{(1-\lambda)v_\lambda}W_j^{-1/3}.\nonumber
\end{align}
Since \(W_j=R_j^{3/2}\), the last two factors on the respective
lines have products \(R_j^{-\lambda}\) and
\(R_j^{-\lambda/3-\lambda^2/6}\). Both equal one for the Coulomb
kernel and are at most one throughout the range. This explains the
weight in the exterior estimate.

\smallskip\noindent\emph{Mass.}
Comparability of \(W\) and \(W_j\) on each cell and
\(\sum_j\zeta_j^2\le1\) for the retained cells give \(\sum_j M_j\le CM\).

\smallskip\noindent\emph{Transverse derivatives.}
The projection estimate above controls the part with \(\zeta_j S\).
For the terms with \(\nabla\zeta_j\), including the gradient defect
in \(Y_j\), use \(g_k^2/F_k\le4h_k\le4F_k\) with zero quotient
on the vacuum set, and \(R_j^{-1+\lambda}\le1\). Thus
\[
 \sum_j Z_j\le C\left(Z+\int_V W F_k\sum_j|\nabla\zeta_j|^2\right)
 \le C(Z+\delta^{-2}M).
\]

\smallskip\noindent\emph{Pair dissipation.}
The cutoff part of \(\sum_j E'_j\) is at most
\(C\delta^{-2}\int_V W h_k U_\lambda[f]\le C\delta^{-2}M\) by the
calculation in \eqref{cut}. For the score part use, within a cell,
\[
 P_v(S_v-S_w)=p_v S_v-p_w S_w-(P_v-P_w)S_w .
\]
Since \(p=P\) on the retained cells, the first difference costs
\(C D_{p,k}\) by bounded overlap.
For the second use \(|P_v-P_w|\le C m_w^{-1/4}|v-w|\) and
\(\int_{|v-w|\le C\delta} f_v\dd v\le C m_w^{-2}\) by energy.
The resulting error is bounded by
\[
 C\delta^{1+\lambda}\int_V F_k m^{-5/2}|S|^2\le C Z ,
\]
since \(|v-w|^2\|K(v-w)\|\le C|v-w|^{1+\lambda}\) and
\(WG\ge m^{-3/2+\lambda}I\). Hence
\(\sum_j E'_j\le C(B'+\delta^{-2}M)\).

Finally \(u_\lambda+v_\lambda=1\). H\"older's inequality gives
\[
 \sum_j M_j^{u_\lambda}Z_j^{v_\lambda}(E'_j)^{1/3}
 \le (\sum_jM_j)^{u_\lambda}(\sum_j Z_j)^{v_\lambda}
          (\sum_j E'_j)^{1/3}.
\]
Here \(2(v_\lambda+1/3)=(5+\lambda)/3\le2\), so the scale loss
is at most \(\delta^{-2}\). In the first sum use
\(\sum_j M_j^{2/3}Z_j\le(\sum_j M_j)^{2/3}\sum_j Z_j\).
These estimates hold first for finite sums and then by exhaustion.
On \(U\), \(\sum_j\zeta_j^{10/3}\ge c>0\) by bounded overlap and
the quadratic partition identity. This proves \eqref{weightednash}.

\subsection{The iteration}
We follow the two-level recurrence of \cite[Section 8]{Xu}, now on
the moving regions \(\Omega_n(t)\).

Let \(t_n=\tau/2+(\tau/4)(1-2^{-n})\) and
\(Y_n=\sup_{t_n\le t\le T}E_n(t)+\int_{t_n}^T B_n\).
Using \eqref{en} with \(u=a\) and \eqref{small} gives
\(Y_0+Y_1\le C R^{-1/6}\). For \(n\ge2\), average \eqref{en}
over \(u\in[t_{n-2},t_n]\), observing \(E_n\le Q_n\), to get
\[
 Y_n\le C \Lambda^n\int_{t_{n-2}}^T Q_n(t)\dd t.
\]
Set \(\mu_n=\int_{\Omega_{n-1}} W F_{k_{n-1}}\).
The choice of two levels of separation allows us to use the full
weight on \(\Omega_{n-1}\), since \(p_{n-2}=P\) there. The elementary
comparisons
\[
 F_{k_{n-1}}\le C4^n\psi_{k_{n-2}},\qquad
 \psi_{k_n}+F_{k_n}\le C \Lambda^n h_{k_{n-1}}^{5/3}
\]
follow from \(\psi_k(x)\ge(x-k)^2/(2x)\) for \(x\ge k\), and
\(1-\sqrt{k_{n-1}/x}\ge c2^{-n}\) on \(x>k_n\), respectively.
In the second estimate use also \(x+x\log_+x\le Cx^{5/3}\)
on \(x\ge k_0\). Hence \(\mu_n\le C4^n E_{n-2}\).

In \eqref{weightednash} take \(U=\Omega_n,\ V=\Omega_{n-1}\),
\(p=p_{n-2}\), \(k=k_{n-1}\), and
\(\delta=\min(1,R2^{-n}/(2c_*))\). Then \(p=P\) on \(V\),
\(\delta^{-2}\le C4^n\), and \(B'\le C B_{n-2}\).
Indeed, the pair integral decreases on raising the threshold at fixed
\(p\), while \(Z\le C L_{p_{n-2},k_{n-2}}\) by \eqref{ell}. Thus
\[
 Q_n\le C \Lambda^n\left[
 \mu_n^{2/3}(B_{n-2}+\mu_n)
 +\mu_n^{u_\lambda}(B_{n-2}+\mu_n)^{v_\lambda+1/3}\right].
\]
For all \(t\ge t_{n-2}\) in the strip,
\(\mu_n(t)\le C4^n Y_{n-2}\). Write \(J_n=[t_{n-2},T]\) and
\(r_\lambda=v_\lambda+1/3\). We have
\(1-r_\lambda=(1-\lambda)/6>0\). In particular
\[
 \int_{J_n}\mu_n^{u_\lambda}(B_{n-2}+\mu_n)^{r_\lambda}
 \le (C4^nY_{n-2})^{u_\lambda}|J_n|^{1-r_\lambda}
 \left(\int_{J_n}(B_{n-2}+\mu_n)\right)^{r_\lambda}
 \le C \Lambda^n Y_{n-2}^{4/3}.
\]
Bounding \(\mu_n^{2/3}\) by its supremum in the first term gives
\(C \Lambda^n Y_{n-2}^{5/3}\). Enlarging \(\Lambda\) gives
\begin{equation}\label{it}
 Y_n\le C \Lambda^n\big(Y_{n-2}^{5/3}+Y_{n-2}^{4/3}\big).
\end{equation}
Choose \(\Lambda_1>\Lambda^3\), then \(0<e_0\le1\) with
\(2Ce_0^{1/3}\Lambda_1^{8/3}\le1\). Take \(R\) large enough that
\(Y_0\le e_0,\ Y_1\le e_0/\Lambda_1\). If
\(Y_{n-2}\le e_0\Lambda_1^{-(n-2)}\), then
\[
 \frac{Y_n}{e_0\Lambda_1^{-n}}
 \le 2Ce_0^{1/3}\Lambda_1^{8/3}
       (\Lambda/\Lambda_1^{1/3})^n\le1 .
\]
Induction gives \(Y_n\le e_0\Lambda_1^{-n}\).
At each \(t\in[\tau,T]\), on \(|v|>2L(t)\) we have
\(p_n=P\) and \(\psi_{k_n}\ge\psi_{2k_0}\). Therefore
\[
 \int_{|v|>2L(t)} W\psi_{2k_0}\le E_n(t)\le Y_n\longrightarrow0 .
\]
Thus \(f(t)\le2k_0\) almost everywhere on this exterior region.
Since \(L(t)\le L(T)<\infty\), Proposition~\ref{local} on the
remaining ball proves the uniform bound in Theorem~\ref{main}.

\section{Time derivatives at large velocities}\label{timesec}
We prove Theorem~\ref{timeprop}. The key is to change the spatial
coordinates near each velocity \(x\) while keeping the time variable
unchanged. In the new coordinates, a parabolic Harnack inequality
compares the solution on an earlier cylinder with \(f(t_+,x)\).
We then use interior estimates to retain this factor through every
order of time differentiation.

Fix \(0<\tau<T<t_+<T_*\) and a closed interval
\(J\subset(0,T_*)\) containing \([\tau,t_+]\) in its interior.
Choose a compact interval \(J_0\subset(0,T_*)\) with
\(J\subset\operatorname{int} J_0\). We work at unit mass as in
Section~\ref{weaksec}. Theorem~\ref{main} shows that \(f\) is
bounded on \(J_0\times\R^3\), so \(A,b,c[f]\) are bounded there
by splitting at distance one. We write
\(\mathcal L_t=A(t,w):D_w^2+2b(t,w)\cdot\nabla_w\) for the operator
in the weak formula \eqref{fp}. We apply the weak formula to fixed spatial tests. Higher time
derivatives will be estimated by differentiating the equation for
the rescaled density.

\subsection{The two spatial scales}
The energy controls the amount of mass at large velocities. The
global bound in Theorem~\ref{main} controls how much of that mass
can lie near the singularity of a convolution kernel.

\begin{lemma}\label{tailconv}
For \(0<p<3\) and \(0\le h\in L^1\cap L^\infty(\R^3)\),
\begin{equation}\label{tailkernel}
 \sup_{w\in\R^3}\int |w-u|^{-p}h(u)\dd u
 \le C_p\|h\|_1^{1-p/3}\|h\|_\infty^{p/3}.
\end{equation}
\end{lemma}
\begin{proof}
If \(h\) has positive mass, split at distance
\(a=(\|h\|_1/\|h\|_\infty)^{1/3}\) from \(w\).
The two parts cost at most \(4\pi a^{3-p}\|h\|_\infty/(3-p)\)
and \(a^{-p}\|h\|_1\). The zero-mass case is immediate.
\end{proof}

Fix \(x=Re\), \(R\) large and \(|e|=1\), and use an orthonormal frame
with first axis \(e\). Write \(z_\perp=z-(e\cdot z)e\). Put
\[
 d=R^{1-\nu/2},\qquad
 W_x(z)=\frac{d^2+|z_\perp|^2}{(d^2+|z|^2)^{\nu/2}},
 \qquad V_x(z)=(d^2+|z|^2)^{1-\nu/2}.
\]
The scale \(d\) measures transverse diffusion over a unit of time.
In the radial direction \eqref{ell} guarantees diffusion of order
at least \(R^{-\nu}\). Nearby particles can increase this coefficient,
so we include their contribution when choosing the radial scale.
Fix \(s_0\in J\) and define
\begin{equation}\label{radsize}
 M_x(t)=R^{-\nu}+\int W_x(x-w) f(t,w)\dd w,\qquad
 r_x=\sqrt{M_x(s_0)} .
\end{equation}
In this section \(C\) is independent of \(R\) and \(e\). Estimates for
\(|q-x|\le L_0d\) hold for every fixed \(L_0\), with constants allowed
to depend on \(L_0\). The frame and \(d\) stay fixed when \(x\) is
replaced by \(q\) in a kernel argument.

\begin{lemma}\label{scales}
On \(J_0\) we have
\[
 R^{-\nu}\le M_x(t)\asymp r_x^2\le Cd^2,\qquad
 \int V_x(x-w) f(t,w)\dd w\le Cd^2 .
\]
For \(|w-x|\le R/2\),
\(\|A(t,w)\|\le Cd^2\) and \(|b(t,w)|\le Cd\).
For every \(\eta>0\) there exists \(\rho_0\in(0,1/4)\) so that,
for all sufficiently large \(R\) and \(|w-x|\le\rho_0R\),
\begin{equation}\label{nearconstant}
 (1-\eta)k_*I_2\le d^{-2}A_{\perp\perp}(t,w)
               \le(1+\eta)k_*I_2,\qquad k_*=(8\pi)^{-1}.
\end{equation}
Here \(A_{\perp\perp}\) is the restriction to \(e^\perp\).
\end{lemma}
\begin{proof}
For \(|w-x|\le R/2\), split the convolution at \(|u|=R/4\).
On \(|u|>R/4\) the mass is \(O(R^{-2})\), so \eqref{tailkernel}
bounds its contribution to \((|\cdot|^{-p}*f)(t,w)\) by
\(C R^{-2(1-p/3)}\). On the remaining ball \(|w-u|\ge R/4\),
and the contribution is at most \(CR^{-p}\). At \(p=\nu-2\) the tail bound is \(o(d^2)\),
and at \(p=\nu-1\) it is \(O(d)\), since
\(2(5-\nu)/3>\nu-2\) and \(2(4-\nu)/3>\nu/2-1\). This proves the coefficient bounds
and the bound on \(V_x\), since \(W_x\le V_x\le |z|^{2-\nu}\).
The comparison for the transverse block uses the full unit mass.
For \eqref{nearconstant} restrict first to \(|u|\le\rho_0R\).
There \(R^{-1}(w-u)=e+O(\rho_0)\), so the normalized transverse
matrix of the kernel is \(k_*I_2+O(\rho_0)\). The remaining mass is
\(O_{\rho_0}(R^{-2})\) and gives \(o_{\rho_0}(d^2)\) before
normalization. Choose \(\rho_0\) first and then \(R\).

It remains to compare times in \eqref{radsize}. Differentiating the
weight gives \(|D^i W_x|\le C d^{-i}W_x\), \(i=1,2\). On
\(|w-x|\le R/2\) this yields \(|\mathcal L_t W_x(x-w)|\le C W_x(x-w)\),
where the operator acts in \(w\). On the complement,
\[
 |\nabla W_x(x-w)|\le C R^{-\nu}(1+|w|),\qquad
 |D^2 W_x(x-w)|\le C R^{-\nu}.
\]
Indeed \((x-w)_\perp=-w_\perp\), and a derivative of the denominator
costs at most \(C/|x-w|\). For each fixed \(x\) the weight and its
first two derivatives are bounded, so outer cutoffs in \eqref{fp}
pass by dominated convergence. The resulting derivative satisfies
\[
 |M_x'(t)|\le C\int W_x(x-w)f(t,w)\dd w
          + C R^{-\nu}\int(1+|w|)f(t,w)\dd w
 \le C' M_x(t)
\]
almost everywhere. The first integral controls the region
\(|x-w|\le R/2\), and the second uses the global bounds for \(A,b\)
on its complement. Integrating the inequality for \(\log M_x\)
between \(s_0\) and \(t\) gives the comparison in both directions.
\end{proof}

\subsection{Transverse concentration}
The denominator in \(W_x\) has been regularized at distance \(d\).
For a lower bound on radial diffusion we must exclude concentration
along the first axis. For an upper bound we must also control the
true singularity at distances smaller than \(d\). The same estimate
does both.

\begin{lemma}\label{tube}
For \(p=3/2\), \(0<\epsilon\le1\), \(t\in J\) and \(|q-x|\le L_0d\),
\begin{equation}\label{tubeest}
 \int_{\substack{|w-x|\le\rho_0R/2\\ |(w-q)_\perp|\le\epsilon d}}
      W_x(x-w)f(t,w)\dd w\le C\epsilon^p r_x^2 ,
\end{equation}
where \(\rho_0\) is chosen in \eqref{nearconstant} with \(\eta=1/20\).
\end{lemma}
\begin{proof}
Choose \(\ell>0\) fixed so \([t-\ell,t]\subset J_0\) for all \(t\in J\).
Use a smooth cutoff \(\chi\) equal to one on \(B_{\rho_0R/2}(x)\),
supported in \(B_{\rho_0R}(x)\), with derivatives of order \(i=1,2\)
bounded by \(C R^{-i}\). For \(s\in[t-\ell,t]\) set
\[
 h=\epsilon^2+t-s,\qquad y=(w-q)_\perp/d,\qquad
 \Phi(s,w)=\epsilon^p h^{-p/2}\exp(-|y|^2/(4\kappa_1 h)),
 \qquad \kappa_1=11k_*/10 .
\]
Write \(B=d^{-2}A_{\perp\perp}(s,w)\). In the support of the cutoff,
\begin{align*}
 \frac{(\partial_s+A:D_w^2)\Phi}{\Phi}
 &=\frac{p/2-\tr B/(2\kappa_1)}{h}
   +\frac{y^T(B-\kappa_1 I_2)y}{4\kappa_1^2 h^2}\\
 &\le -c\big(h^{-1}+|y|^2/h^2\big)
\end{align*}
by \eqref{nearconstant}. Indeed
\(\tr B/(2\kappa_1)-p/2\ge19/22-3/4=5/44\) and
\(\kappa_1 I_2-B\ge(k_*/20)I_2\).
The drift adds at most \(C|y|/h\) to the quotient by
\(|b|\le Cd\). Put \(Q=\chi^2 W_x(x-w)\). The coefficient bounds in
Lemma~\ref{scales} give
\[
 |\mathcal L_s Q|\le C W_x(x-w),\qquad
 |\nabla Q|\le C d^{-1}\chi W_x(x-w).
\]
In the product rule the cross term \(2\nabla Q\cdot A\nabla\Phi\)
is at most \(C\chi W_x\Phi |y|/h\) in absolute value. Young's
inequality absorbs the terms linear in \(|y|/h\) into the negative
quadratic term times \(\chi^2 W_x\), with remainder \(C W_x\Phi\).
Consequently
\[
 (\partial_s+\mathcal L_s)(Q\Phi)\le C W_x(x-w)\epsilon^p h^{-p/2}.
\]
Use this smooth compact test in \eqref{fp}. At \(t-\ell\),
\(\Phi\le C_\ell\epsilon^p\). Lemma~\ref{scales} and \(p<2\) give
\[
 \int Q\Phi(t,\cdot)f(t)\le
 C r_x^2\epsilon^p\left(1+\int_0^\ell(\epsilon^2+u)^{-p/2}\dd u\right)
 \le C' r_x^2\epsilon^p .
\]
At \(t\) the exponential is bounded below on the tube in
\eqref{tubeest}. This proves the estimate.
\end{proof}

\subsection{Uniformly parabolic coordinates}
Use \(D_x=\operatorname{diag}(r_x,d,d)\) in the chosen orthonormal
frame. Write \(d_1=r_x\) and \(d_2=d_3=d\). For bounded centers below
the threshold specified in the proof take \(D_x=I\) in the standard
frame. In the new coordinates the parabolic distance is
\(|y-y'|+|t-t'|^{1/2}\). We keep the center, the frame and both scales
fixed when comparing two points in a cylinder.

\begin{lemma}\label{charts}
For \(q=x+D_x y\), the matrix
\(\mathcal A_x(t,y)=D_x^{-1}A(t,q)D_x^{-1}\) is uniformly elliptic
and bounded in \(C^\sigma(J\times B_4)\) independently of \(x\).
One can take \(\sigma=1/7\). The scalar \(c[f](t,q)\) is uniformly bounded
there. In addition, for any family of signed densities \(g(t,w)\)
on a subinterval \(J'\subset J\) satisfying
\begin{align}
 |g(t,w)|&\le C f(t_+,w),\nonumber\\
 |g(t,w)-g(s,w)|&\le C|t-s|^{\omega/2}f(t_+,w),\qquad 0<\omega\le1,
 \label{dominate}
\end{align}
the matrices \(D_x^{-1} A[g](t,q)D_x^{-1}\) have a uniform
\(C^{\min(\sigma,\omega)}\) bound on \(J'\times B_4\).
\end{lemma}
\begin{proof}
The bound for \(c[f]\) follows from mass and the bound for \(f\)
on \(J_0\). We treat large \(R\) first. It suffices to consider \(|q-x|\le L_0d\) for a fixed large \(L_0\).
Choose \(L_0\) using \(r_x\le Cd\) from Lemma~\ref{scales} so that
\(|D_x y|\le L_0d\) on \(B_4\). Then choose the threshold for \(R\).
The triangle inequality gives
\[
 d+|q-w|\asymp d+|x-w|,\qquad
 d+|(q-w)_\perp|\asymp d+|(x-w)_\perp|.
\]
Thus each of \(W_x,V_x\) changes by at most a fixed factor under
the shift. We use \(p=3/2\) as in Lemma~\ref{tube}.

\smallskip\noindent\emph{Removing the small ball.}
On \(|q-w|\le\epsilon d\), the weight \(W_x(x-w)\) is bounded below
by \(c_{L_0} d^{2-\nu}\). This ball lies in the tube of Lemma~\ref{tube}
for large \(R\). Thus its mass is at most
\(C\epsilon^p d^{\nu-2} r_x^2\). On the shell
\(2^{-k-1}\epsilon d<|q-w|\le2^{-k}\epsilon d\), apply this mass
bound with \(2^{-k}\epsilon\) and bound the kernel at the inner
radius. Summing over \(k\ge0\) gives
\begin{equation}\label{smallball}
 \int_{|q-w|\le\epsilon d}|q-w|^{2-\nu} f(t,w)\dd w
 \le C\epsilon^{p+2-\nu}r_x^2,\qquad p+2-\nu\ge 1/2 .
\end{equation}
For \(|q-w|\ge d\), \(K_{11}(q-w)\le C W_x(q-w)\), and the
transverse diagonal entries are bounded by \(C V_x(q-w)\).
The integrals of the two weights are bounded by \(C r_x^2\)
and \(Cd^2\), respectively, by Lemma~\ref{scales} and the comparison
under shifts. On the remaining ball use \eqref{smallball} with
\(\epsilon=1\). Thus \(A_{11}\le Cr_x^2\) and
\(A_{22}+A_{33}\le Cd^2\), since \(r_x\le Cd\). Positivity gives
\(|A_{ij}|^2\le A_{ii}A_{jj}\), hence \(|A_{ij}|\le C d_i d_j\).

\smallskip\noindent\emph{Lower bound.}
On \(|w-x|>\rho_0R/2\) the integral of \(W_x(x-w) f(t,w)\) is at
most \(C R^{-\nu}\int(1+|w|^2)f(t,w)\dd w\). In the remaining ball
the tube contributes at most \(C\epsilon^p r_x^2\). Off that tube, \(u=|(q-w)_\perp|>\epsilon d\), so
\(d^2+|(x-w)_\perp|^2\le C_{L_0}\epsilon^{-2}u^2\).
Also \(|q-w|^\nu\le C_{L_0}(d^2+|x-w|^2)^{\nu/2}\). These two
inequalities give \(W_x(x-w)\le C_{L_0}\epsilon^{-2} K_{11}(q-w)\).
Consequently, by the time comparison in Lemma~\ref{scales},
\[
 r_x^2\le C R^{-\nu}+C\epsilon^p r_x^2+
                   C_{L_0}\epsilon^{-2} A_{11}(t,q).
\]
Fix \(\epsilon\) small enough to absorb the middle term.
Since \(m(q)\asymp R\), \eqref{ell} gives
\(R^{-\nu}\le C A_{11}(t,q)\), so \(r_x^2\le C A_{11}(t,q)\).
For the transverse directions write \(\Pi_q^\perp=I-\widehat q\otimes
\widehat q\). The angle between \(e\) and \(\widehat q\) is \(O(d/R)\).
With \(A=A(t,q)\), we obtain
\[
 d^2|\xi_\perp|^2
 \le 2d^2|\Pi_q^\perp\xi|^2+C d^4 R^{-2}|\xi|^2
 \le C'|\xi|_A^2 .
\]
Indeed \(d^4R^{-2}\le R^{-\nu}\), and \eqref{ell} controls both
\(R^{-\nu}|\xi|^2\) and \(d^2|\Pi_q^\perp\xi|^2\). By the upper bound
on the transverse block, \(|\xi_\perp|_A^2\le C d^2|\xi_\perp|^2\).
Finally
\[
 r_x^2\xi_1^2\le C|\,\xi_1 e\,|_A^2
 \le 2C(|\xi|_A^2+|\xi_\perp|_A^2)\le C'|\xi|_A^2 .
\]
Thus \(|\xi|_A^2\ge c|D_x\xi|^2\). Taking \(\xi=D_x^{-1}\xi'\)
gives the desired lower bound for the full normalized matrix.

\smallskip\noindent\emph{Truncating the kernel.}
Choose a smooth radial function \(0\le\chi\le1\) on \(\R^3\)
vanishing on \(B_{1/2}\) and equal to one outside \(B_1\). Set
\[
 K^\epsilon(z)=\chi(z/(\epsilon d))K(z),\qquad
 A^\epsilon(t,q)=\int K^\epsilon(q-w) f(t,w)\dd w,
 \qquad 0<\epsilon\le1 .
\]
The value of the truncated kernel at zero is zero. By
\eqref{smallball} and \(r_x\le Cd\), for all \(i,j\),
\[
 \frac{|A_{ij}(t,q)-A^\epsilon_{ij}(t,q)|}{d_i d_j}
 \le C\epsilon^{p+2-\nu}\frac{r_x^2}{d_i d_j}
 \le C\epsilon^{1/2}.
\]
We estimate the derivatives of the truncated entries before dividing
by \(d_i d_j\). Each entry must recover its own normalization from
the integral.

\smallskip\noindent\emph{Derivatives of the three types of entries.}
For \(0\le\ell\le2\) we claim
\begin{equation}\label{cutder}
 |D_z^\ell K^\epsilon_{ij}(z)|
 \le C\epsilon^{-3}d^{-\ell}
 \begin{cases}
 W_x(z),& i=j=1,\\
 \sqrt{W_x(z)V_x(z)},&\text{exactly one of }i,j\text{ equals }1,\\
 V_x(z),& i,j\in\{2,3\}.
 \end{cases}
\end{equation}
Write \(r=|z|\) and \(u=|z_\perp|\). On \(r\le d\) all three
weights are comparable to \(d^{2-\nu}\). On
\(\epsilon d/2\le r\le d\), homogeneity and the product rule bound
the left side by \(C(\epsilon d)^{2-\nu-\ell}\).
Indeed each derivative on the cutoff costs \(C/(\epsilon d)\)
and is supported where \(r\asymp\epsilon d\).
Since \(\nu-2+\ell\le3\), this proves \eqref{cutder} for \(r\le d\).

For \(r\ge d\) the cutoff is one. The common denominator gives
\(|D_z^k r^{-\nu}|\le C d^{-k}r^{-\nu}\) for \(k=0,1,2\).
The numerators in \(8\pi K\) require different estimates.

\smallskip\noindent\emph{Radial entry.}
The numerator of \(8\pi K_{11}\) is \(u^2\).
Its size and the sizes of its first two derivatives are bounded
by \(u^2,2u,2\), respectively, in operator norm. At order \(k\)
these are at most \(C d^{-k}(d^2+u^2)\).
The product rule gives \(C d^{-\ell}(d^2+u^2)r^{-\nu}\),
which is at most \(C' d^{-\ell} W_x(z)\).

\smallskip\noindent\emph{Mixed entries.}
For \(j=2,3\) the numerator of \(8\pi K_{1j}\) is \(-z_1z_j\).
The three bounds are \(ru,2r,2\). They are at most
\(C d^{-k}r(d^2+u^2)^{1/2}\) because \(r\ge d\).
After multiplication by \(r^{-\nu}\), the weight
\(r^{1-\nu}(d^2+u^2)^{1/2}\) is comparable to
\(\sqrt{W_x(z)V_x(z)}\). Symmetry gives the other mixed entries.

\smallskip\noindent\emph{Transverse block.}
For \(i,j\in\{2,3\}\) the numerator is
\(r^2\delta_{ij}-z_i z_j\). Its derivatives of order \(k\) are
bounded by \(C r^{2-k}\le C d^{-k}r^2\).
Now \(r^{2-\nu}\asymp V_x(z)\). This completes \eqref{cutder}.

\smallskip\noindent\emph{Spatial increments.}
With \(z=q-w\), the three integrals against \(f(t,w)\dd w\) obey
\[
 \int W_x f\le C r_x^2,\qquad
 \int \sqrt{W_xV_x}\,f
 \le\left(\big(\int W_x f\big)\big(\int V_x f\big)\right)^{1/2}\le C r_x d,\qquad
 \int V_x f\le Cd^2.
\]
Here we used the shift comparison, Lemma~\ref{scales} and
Cauchy--Schwarz. Thus the integral of the right side of \eqref{cutder}
is bounded by \(C\epsilon^{-3}d^{-\ell}d_i d_j\).
For a derivative in \(y_k\), the chain rule contributes
\(d_k\le Cd\). Consequently \(A^\epsilon_{ij}(t,x+D_xy)/(d_i d_j)\)
is Lipschitz in \(y\) with constant \(C\epsilon^{-3}\).

\smallskip\noindent\emph{Time increments.}
At fixed \(q\), \eqref{fp} gives for almost every \(t\)
\[
 \partial_t A^\epsilon_{ij}(t,q)=
 \int f(t,w)\left[
 A(t,w):D_z^2K^\epsilon_{ij}(z)-2b(t,w)\cdot\nabla_z K^\epsilon_{ij}(z)
 \right]_{z=q-w}\dd w .
\]
The minus sign comes from differentiating \(q-w\) in \(w\).
For fixed \(x,\epsilon\) the kernel and its first two derivatives
are bounded. The cutoff argument in \eqref{taildiff} therefore gives
an absolutely continuous function of time. We split this integral
only after applying the weak equation.

On \(|w-x|\le R/2\), Lemma~\ref{scales} gives
\(\|A(t,w)\|\le Cd^2\) and \(|b(t,w)|\le Cd\).
These factors cancel \(d^{-2}\) and \(d^{-1}\) in \eqref{cutder}.
The three weight integrals above bound the radial, mixed and
transverse contributions by
\(C\epsilon^{-3}r_x^2\), \(C\epsilon^{-3}r_x d\) and
\(C\epsilon^{-3}d^2\), respectively.

On \(|w-x|>R/2\), we only use the global bounds on \(A,b\).
Here \(r=|q-w|\ge R/3\) for large \(R\), so \(K^\epsilon=K\).
By homogeneity \(|D_z^2K_{ij}|\le C R^{-\nu}\) in every entry.
The gradient bound \(C R^{1-\nu}\) needs refinement in the
radial entry. We give the three estimates for this outer integral.

\smallskip\noindent\emph{Radial entry.}
Differentiating \(u^2r^{-\nu}\) and using \(u\le r\) gives
\[
 |\nabla K_{11}|\le C(ur^{-\nu}+u^2r^{-1-\nu})
 \le C R^{-\nu}(1+|w|).
\]
Indeed \(u\le |(q-x)_\perp|+|w_\perp|\le L_0d+|w|\).
Mass and energy thus bound the integral by
\(CR^{-\nu}\int(1+|w|)f(t,w)\dd w\le C' r_x^2\).

\smallskip\noindent\emph{Mixed entries.}
For \(j=2,3\), differentiating \(z_1z_j r^{-\nu}\) costs at most
\(C r^{1-\nu}\). Including the Hessian and using mass, we obtain
\[
 C(R^{1-\nu}+R^{-\nu})\le C'R^{1-\nu}
 = C'R^{-\nu/2}d\le C' r_x d .
\]

\smallskip\noindent\emph{Transverse block.}
The same gradient order follows by differentiating
\((r^2\delta_{ij}-z_i z_j)r^{-\nu}\) for \(i,j\in\{2,3\}\).
Here the required normalization is \(d^2\), and the integral costs
\[
 C(R^{1-\nu}+R^{-\nu})\le C'R^{-1} d^2\le C'd^2 .
\]
Combining the two regions and using symmetry gives, almost everywhere,
\[
 \begin{aligned}
 |\partial_t A^\epsilon_{11}(t,q)|&\le C\epsilon^{-3} r_x^2,\\
 |\partial_t A^\epsilon_{1j}(t,q)|&\le C\epsilon^{-3} r_x d
       &&(j=2,3),\\
 |\partial_t A^\epsilon_{ij}(t,q)|&\le C\epsilon^{-3} d^2
       &&(i,j=2,3).
 \end{aligned}
\]
Dividing by \(d_i d_j\) gives the same time Lipschitz constant
\(C\epsilon^{-3}\) for every normalized entry.

\smallskip\noindent\emph{Passing to the full coefficient.}
For \(h=|y-y'|+|t-t'|^{1/2}\le1\) we have
\(|y-y'|+|t-t'|\le h\). The truncation and the two Lipschitz
estimates therefore give
\[
 \|\mathcal A_x(t,y)-\mathcal A_x(t',y')\|
 \le C(\epsilon^{1/2}+\epsilon^{-3}h).
\]
Take \(\epsilon=h^{2/7}\) for \(h>0\). Both terms are \(h^{1/7}\).
For \(h>1\) use boundedness.

For bounded centers take the cutoff at distance \(\epsilon\) with
\(D_x=I\). Local ellipticity follows from \eqref{ell}.
Boundedness of \(f\) gives a truncation error \(C\epsilon^{5-\nu}\)
by integration in three dimensions. The kernel derivatives through
order two are bounded by \(C\epsilon^{-3}\). The same weak equation,
the global bounds on \(A,b\) and mass give both Lipschitz bounds.
Thus the same exponent applies there.

\smallskip\noindent\emph{Signed inputs.}
For \eqref{dominate} the spatial argument uses \(C f(t_+)\) as a
majorant, with the same truncation error and spatial Lipschitz
estimate. For the time increment, the normalized matrix kernel
\(D_x^{-1}K(q-w)D_x^{-1}\) is positive semidefinite. Its trace
bounds the absolute value of each entry. The integral of this trace
against \(f(t_+)\) is \(\tr\mathcal A_x(t_+,y)\le C\).
The second inequality of \eqref{dominate} therefore gives a bound
\(C|t-s|^{\omega/2}\) in each entry. This proves the last assertion.
\end{proof}

\subsection{Differentiation in time}
\begin{proof}[Proof of Theorem~\ref{timeprop}]
Put \(F_x(t,y)=f(t,x+D_x y)\) and \(\mathfrak c_x(t,y)=c[f](t,x+D_xy)\).
Theorem~\ref{A} gives a classical solution of
\begin{equation}\label{renorm}
 \partial_t F_x=\mathcal A_x:D_y^2F_x+\mathfrak c_x F_x
\end{equation}
on \(J\times B_4\). By Lemma~\ref{charts} all ellipticity and
coefficient bounds are independent of the center \(x\). We use the
interior H\"older and Harnack inequalities for linear uniformly
parabolic equations in nondivergence form with bounded zeroth-order
coefficient, and the interior parabolic Schauder estimate
\cite{Lieberman,Krylov}. We use the Harnack inequality only for
the nonnegative solution \(F_x\) itself. Equivalently, if
\(0\le \mathfrak c_x\le M\), then \(F_x\) is a supersolution for the principal
operator and \(e^{-M(t-s)}F_x\) is a subsolution on a cylinder
starting at \(s\). The weak Harnack and local maximum inequalities
therefore give the usual forward comparison with a uniform factor
on bounded intervals.

First, \(F_x\) has a uniform interior H\"older bound by the boundedness
of \(\mathfrak c_x F_x\). If \(\lambda=0\), this also treats \(\mathfrak c_x=F_x\).
If \(0<\lambda<1\), omit the part of \(c_\lambda\) on the ball of
radius \(\epsilon\) with a smooth cutoff. The error in \(c[f]\)
is \(O(\epsilon^\lambda)\) by boundedness of \(f\). The remainder
has first spatial and time derivatives bounded by \(C\epsilon^{-5}\)
by \eqref{fp}, since the truncated kernel and its first two
derivatives have this bound and \(A,b\) are bounded. For parabolic
distance \(0<h\le1\), taking \(\epsilon=h^{1/(5+\lambda)}\) in
\(C(\epsilon^\lambda+\epsilon^{-5}h)\) gives exponent
\(\lambda/(5+\lambda)\). The change to \(y\) preserves the estimate
since \(\|D_x\|\le C\).
Fix a common exponent \(0<\zeta<1\) strictly below these exponents,
the exponent in Lemma~\ref{charts} and, when \(\lambda>0\), \(\lambda\).
All subsequent norms are interior. Write \(C^{2+\zeta}\) for the
parabolic Schauder norm (one time derivative counts as two spatial
derivatives).

Let \(I'\) be any compact interval inside
\((\inf J,t_+)\). For any \(0<L<3\), Harnack on a finite chain
of interior cylinders gives
\[
 \sup_{I'\times B_L} F_x\le C_{I',L} f(t_+,x).
\]
To see uniformity, join \((t,y)\in I'\times B_L\) to \((t_+,0)\)
by a straight segment in these coordinates. Divide the time gap
into \(m_0\) equal steps of length \(\delta=(t_+-t)/m_0\).
The spatial step is at most \(L/m_0\). Since
\(t_+-\sup I'>0\), a fixed sufficiently large \(m_0\) makes this
step smaller than a fixed small multiple of \(\sqrt\delta\)
and keeps the Harnack cylinders inside \(J\times B_4\). Neither
the number of steps nor the comparison factor depends on \(x\).

Enlarge \(I'\) and \(B_L\) slightly, retaining their strict margins.
Use the comparison there and apply the interior Schauder estimate
to \eqref{renorm} on the original cylinder. This proves \(j=0\) in
\begin{equation}\label{indtime}
 \|\partial_t^j F_x\|_{C^{2+\zeta}(I'\times B_L)}
 \le C_{j,I',L} f(t_+,x).
\end{equation}
In this estimate \(\mathfrak c_x\) is a coefficient of the linear equation.
This use of the homogeneous estimate retains the factor \(f(t_+,x)\).

\smallskip\noindent\emph{Coefficient derivatives.}
Suppose \eqref{indtime} holds through \(j-1\), \(j\ge1\), for every
such interval and radius. The norm at order \(j-1\) already includes
one more time derivative in \(C^\zeta\). Thus \(\partial_t^j F_x\)
exists and has \(C^\zeta\) norm at most \(C f(t_+,x)\) before we
differentiate any coefficient at order \(j\). In particular, taking
the chart centered at each \(w\) and evaluating at its origin shows
that \(g_i=\partial_t^i f\), \(0\le i\le j\), satisfy
\eqref{dominate} with \(\omega=\zeta\). The dominating density is
the same for every time in the interval. Since
\((|K|*f(t_+))(q)\) and \(c[f(t_+)](q)\) are finite, the fundamental
theorem of calculus and Fubini give
\[
 \partial_t^i A[f]=A[g_i],\qquad
 \partial_t^i c[f]=c[g_i]\quad (0\le i\le j).
\]
At \(\lambda=0\) the second equality is pointwise.
Lemma~\ref{charts} now bounds \(\partial_t^i\mathcal A_x\) in
\(C^\zeta\) uniformly. For \(0<\lambda<1\), the time estimate for
\(c[g_i]\) follows directly from \eqref{dominate}. For spatial shifts
of length \(h\le1/4\), the two balls of radius \(2h\) about the
singularities cost \(C h^\lambda\) by the uniform bound on \(g_i\).
Outside those balls up to distance one, the cost is bounded by
\(C h\int_{2h}^2 r^{\lambda-2}\dd r\le C' h^\lambda\).
At larger distances use the uniform \(L^1\) bound on \(g_i\).
For \(\lambda=0\) use the \(C^\zeta\) bound on \(\partial_t^i F_x\)
itself. This proves uniform \(C^\zeta\) control of every coefficient
derivative needed at this step.

\smallskip\noindent\emph{Gaining two spatial derivatives.}
To justify the next Schauder estimate, write
\(F_{x,i}=\partial_t^i F_x\) and \(L_x=\mathcal A_x:D_y^2+\mathfrak c_x\).
At order \(j-1\) the differentiated equation is
\[
 (\partial_t-L_x)F_{x,j-1}
 =\sum_{i=1}^{j-1}\binom{j-1}i(\partial_t^i L_x)F_{x,j-1-i}.
\]
The sum is empty at \(j=1\). Take a forward time difference quotient
with increment \(h>0\) on a slightly larger interval. The leading
operator may be kept at time \(t\), with the additional term
\[
 \frac{L_x(t+h)-L_x(t)}h\,F_{x,j-1}(t+h).
\]
In fact, writing \(\Delta_h G(t)=(G(t+h)-G(t))/h\), we used
\(\Delta_h(LG)=L(t)\Delta_hG+(\Delta_hL)G(t+h)\).
The coefficient quotients are averages of coefficient derivatives
of order at most \(j\). Quotients of \(F_{x,l}\) on the right have
\(l\le j-2\), so are averages of functions controlled in \(C^{2+\zeta}\)
by the induction hypothesis. Hence the whole right side has
\(C^\zeta\) norm at most \(C f(t_+,x)\). The unknown quotient has
the same supremum bound from \(\partial_t^j F_x\).
The interior Schauder estimate yields \eqref{indtime} uniformly for
the quotient. Compactness on a smaller cylinder and passage in the
H\"older inequalities prove \eqref{indtime} for its limit, together
with the differentiated equation at order \(j\). The intervals and
radii were arbitrary, so the induction continues to every finite order.

\smallskip\noindent\emph{Mixed derivatives.}
Taking \(y=0\) and \(I'=[\tau,T]\) gives the claimed pointwise bound.
To obtain all mixed derivatives
we now induct on time order alone. Theorem~\ref{A} supplies every
velocity derivative of \(g_0=f\). Suppose \(g_0,\dots,g_{j-1}\)
have continuous velocity derivatives of all orders locally. Then so
do \(A[g_i]\) and \(c[g_i]\) for \(i<j\). In the near convolutions
differentiate \(g_i\) on a larger compact set, and in the far
convolutions differentiate the smooth kernel, using \eqref{dominate}
for domination. The already proved differentiated equation reads
\[
 g_j=\sum_{i=0}^{j-1}\binom{j-1}i
 \big(A[g_i]:D_v^2g_{j-1-i}+c[g_i]g_{j-1-i}\big).
\]
Its right side has every continuous velocity derivative locally.
Integrating \(g_j=\partial_t g_{j-1}\) over a compact time interval
and then differentiating in velocity also shows that these mixed
derivatives commute. This closes the induction.
\end{proof}

Theorem~\ref{timeprop} also gives smoothness as a map into
\(L^1(m^2\dd v)\) on the open time interval. Indeed the difference
quotients of \(\partial_t^j f\) on a slightly smaller interval are
bounded by \(C_{j+1} f(t_+,\cdot)\). Dominated convergence gives
differentiability in this norm, and the same argument gives
continuity of each derivative.

\section{A bound independent of the solution}\label{extra}
We now specialize to \(\gamma=-3\). The modulus in \eqref{tails} entered the proof through the absorption
of the commutator in Proposition~\ref{wfi}. Once the qualitative
boundedness in Theorem~\ref{main} is known, we can remove this
dependence by applying two earlier results to a problem restarted
at a strictly positive time. This section uses the macroscopic
estimate of \cite[Theorem 1.1]{Xu} as an input. No part of the proofs
of Theorems~\ref{main} and~\ref{timeprop} requires that estimate.

\begin{theorem}[Macroscopic bound for the Coulomb potential]\label{uniform}
Let \(f\) be as in Theorem~\ref{main} with \(\gamma=-3\).
Normalize the mass to one,
the mean to zero and the energy to three. If \(\HH(f_0)\le H\), then
for every \(0<\tau<T_*\),
\[
 \sup_{\tau\le t<T_*}\|f(t)\|_\infty\le C(H,\tau).
\]
\end{theorem}
\begin{proof}
Fix any such \(t\), put \(\tau_0=\tau/2\), and set
\(g(u)=f(t-\tau_0+u)\), \(0\le u\le \tau_0\). Theorem~\ref{main} makes \(g\)
bounded throughout this interval, with a possibly solution-dependent
bound. By \eqref{heq}, \(\HH(g(0))\le H\).

Choose smooth normalized densities \(g_0^j\) with Gaussian upper
bounds, finite Fisher information and
\[
 \sup_j\|g_0^j\|_\infty=:M_0<\infty,\qquad
 \HH(g_0^j)\le H+1,\qquad
 \mathcal W_2(g_0^j,g(0))\longrightarrow0 ,
\]
where \(\mathcal W_2\) is the quadratic Wasserstein distance.
Cut \(g(0)\) off on growing balls, normalize its mass,
convolve with compact smooth probability kernels of shrinking support
and add a vanishing Gaussian component by convex combination. Center
and dilate to restore the first two moments. The densities converge
in \(L^1(m^2\dd v)\) since the affine changes tend to the identity.
The entropies converge by boundedness and uniform energy tails
(use the split at \(e^{-m^2}\) for the negative part), so discarding
a finite prefix suffices. Each density has a positive Gaussian part
and is Gaussian outside a compact set.

Let \(g^j\) be the classical solutions of
\cite[Theorem 1.2]{GS}, with time rescaled to \eqref{eq:land}.
We spell out why they meet the uniform-in-time Schwartz condition
in \cite[Section 1]{Xu}. On each compact positive-time interval,
\cite[Theorems 2.1 and 2.3 and the proof of Theorem 1.2]{GS} give
bounds on all derivatives and a Maxwellian upper bound, allowed to
depend on \(j\) and the interval. For any integer \(l\ge1\) and
\(0<\delta\le1\), the rescaled interior interpolation inequality is
\[
 |D^l g^j(u,v)|\le C_l\big(\delta^{-l}
       \|g^j(u)\|_{L^\infty(B_\delta(v))}
       +\delta\|D^{l+1}g^j(u)\|_{L^\infty(B_\delta(v))}\big).
\]
It follows by Taylor expansion on the unit ball after rescaling,
using equivalence of norms on polynomials of degree at most \(l\).
Taking \(\delta=m(v)^{-q}\) gives decay of order \(q\) for every
\(q\ge1\), uniformly on the interval.

For \(0<\epsilon<\tau_0\), apply
\cite[Theorem 1.1]{Xu} starting at \(\epsilon/2\), using entropy
monotonicity and the conserved normalizations. It follows that
\[
 \sup_j\sup_{\epsilon\le u\le \tau_0}\|g^j(u)\|_\infty
 \le C(H+1,\epsilon/2,\tau_0).
\]
Here one may apply the estimate on an interval of length \(\tau_0\)
after the shifted start, since the approximants are global.
For \(0\le u\le\min(\tau_0,(2M_0)^{-1})\), comparison with
\(M_0/(1-M_0u)\) for \(\partial_u g^j=A[g^j]:D^2 g^j+(g^j)^2\)
gives \(\|g^j(u)\|_\infty\le 2M_0\). For detail, the Maxwellian bound for each
approximant on the finite interval, including the continuous initial
datum, allows us to choose a ball outside which \(g^j\le M_0\)
throughout the comparison. Inside the ball the difference from the
barrier solves a linear parabolic equation with bounded zeroth-order
coefficient \(g^j+M_0/(1-M_0u)\). The maximum principle after an
exponential time factor applies since the difference is nonpositive
on the parabolic boundary. The radius may depend on \(j\).
Together these imply \(\sup_j\int_0^{\tau_0}\|g^j(u)\|_\infty\dd u<\infty\).

The weak formulation in \cite[Definition 1]{F} follows from
\eqref{fp} by cutoff for \(C_b^2\) tests, using bounded density and
mass to integrate both kernels. With the notation of \cite{F}, the
diffusion kernel there is \(8\pi K\) and the generator uses half of
this kernel. Thus \(g(4\pi s)\) and \(g^j(4\pi s)\) satisfy that
formulation on \(0\le s\le \tau_0/(4\pi)\). The second moments are constant,
and \(g\) itself belongs to \(L^1([0,\tau_0],L^\infty)\) by the qualitative
result. Fournier's stability theorem \cite[Theorem 2(ii)]{F} yields
\(\mathcal W_2(g^j(\tau_0),g(\tau_0))\to0\).
Taking \(\epsilon=\tau_0/2\) in the displayed macroscopic estimate and
testing the limit against nonnegative compactly supported functions
gives the claimed bound, independent of \(M_0,t\) and the solution.
\end{proof}

\begin{remark}[The initial trace]\label{trace}
The restart is at \(t-\tau_0\ge\tau/2\). Fournier's uniqueness criterion
\cite[Theorem 2(i)]{F} requires \(\int_0^{\tau_0}\|f(s)\|_\infty\dd s<\infty\)
to start at zero. The estimate for each positive waiting time does
not give this integral. For a scaling comparison, a Coulomb packet
of mass \(\mu\) and width \(\varrho\) has density scale
\(\mu/\varrho^3\) and self-diffusion scale \(\mu/\varrho\).
Its diffusion time scale is therefore \(\varrho^3/\mu\).
The reciprocal-time scale suggested for the maximum would be
logarithmically nonintegrable. This calculation gives no lower bound
on an actual solution and makes no assertion of nonuniqueness.
\end{remark}

\paragraph{Acknowledgment.}
Under the author's guidance, GPT developed the mathematical arguments
and drafted and revised the manuscript. The author directed the research
and personally checked and understood parts of the argument. This
revision addresses a referee report. GPT assisted with further proof
checks, and selected identities and inequalities were checked with
SymPy. These checks do not constitute a complete independent human
verification.

\appendix
\section{Projected weak derivatives}\label{appbase}
We verify the first bound in \eqref{base} directly for weak derivatives. At a time of finite
dissipation set \(z_0=v-w\), and, for \(i\ne j\), let
\[
 Q_{ij}=\big[z_{0,i}(\partial_{v_j}-\partial_{w_j})
            -z_{0,j}(\partial_{v_i}-\partial_{w_i})\big]F .
\]
Then \(\iint |Q_{ij}|^2/(F|z_0|^\nu)\le C\D(f)\). Indeed, away from
the diagonal the projected derivative of \(\sqrt F\) gives this
inequality by the Sobolev chain rule along rotations. One can apply
the rule on annuli in the relative coordinate, where the angular
derivatives of \(\sqrt F\) are square integrable. A radial cutoff
commutes with these rotations, and \(Q_{ij}\) is locally integrable
by the bound, so the distributional identity extends across the diagonal.

Choose a smooth cutoff \(0\le\rho\le1\) equal to one on \(B_B\) and
supported in \(B_{2B}\). Let \(c_0\) be the mean of \(\rho f\) after
normalization and \(\Sigma=\int (w-c_0)\otimes(w-c_0)\rho(w)f_w\dd w\).
The slab argument for \eqref{ell} gives \(\Sigma\ge cI\). Consequently
\(\theta_j(w)=\rho(w)[\Sigma^{-1}(w-c_0)]_j\) has uniformly bounded
\(C^1\) norm, with \(\int\theta_j f=0\) and \(\int w\theta_j f=e_j\),
the \(j\)-th coordinate vector. Testing in \(w\) gives
\[
 \int \theta_j(w) Q_{ij}(v,w)\dd w
 =\partial_i f_v+
 f_v\int f_w\big(z_{0,i}\partial_j\theta_j(w)-z_{0,j}\partial_i\theta_j(w)\big)\dd w ,
\]
where the derivatives act on \(\theta_j\) only and \(i,j\) are fixed.
The last term is bounded by \(Cm(v)f_v\). Cauchy--Schwarz bounds the
square of the left side by
\(C m(v)^\nu f_v\int |Q_{ij}|^2/(F|z_0|^\nu)\dd w\).
Since \(m^\nu\le m^3\), this gives \(\nabla f\in L^1_{\rm loc}\) and the claimed estimate by
applying the chain rule to \(\sqrt{f+\varepsilon}\) locally and then
letting \(\varepsilon\downarrow0\).

\section{The large-time angular bound}\label{constants}
Let \(M=\|\nabla\log\sqrt{H_ug}\|_\infty\), with \(g\) as in
Lemma~\ref{ang} and of positive mass. Relative to normalized area,
the even spherical heat kernel is
\(1+\sum_{\ell\ge2,\ \ell\ {\rm even}}(2\ell+1)
 e^{-\ell(\ell+1)u}P_\ell(\omega\cdot\theta)\), with \(P_\ell(1)=1\).
The minimum of \(P_2\) is \(-1/2\) and its angular derivative is bounded
by \(3/2\). For the remaining terms use \(|P_\ell|\le1\) and Markov's
polynomial inequality \(|P_\ell'|\le\ell^2\). For \(u\ge2/5\), after
factoring out \(e^{-6u}\), their absolute sum is below \(0.04\) and
their gradient sum is below \(0.55\). Indeed the first bounds are
\(9e^{-28/5}\) and \(144e^{-28/5}\), respectively, and the ratios of
successive bounds are below \(0.001\). In fact for \(\ell\ge4\) even,
both ratios are bounded by
\[
 \frac{2\ell+5}{2\ell+1}\frac{(\ell+2)^2}{\ell^2}
 \exp(-(4\ell+6)2/5)\le\frac{13}{9}\frac{36}{16}e^{-44/5}<10^{-3}.
\]
 The kernel is therefore at least
\(1-2.54 e^{-6u}>0.76\), with gradient at most \(8.05e^{-6u}\).
Integration against the initial density gives \(2M\le11e^{-6u}\).

\end{document}